\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  english,
  11pt,
  reqno]{amsart}
\usepackage{xcolor}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} % provide euro and other symbols
\else % if luatex or xetex
  \usepackage{unicode-math} % this also loads fontspec
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{% use microtype if available
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} % disable protrusion for tt fonts
}{}
\usepackage{longtable,booktabs,array}
\usepackage{calc} % for calculating minipage widths
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\newsavebox\pandoc@box
\newcommand*\pandocbounded[1]{% scales image to fit in text height/width
  \sbox\pandoc@box{#1}%
  \Gscale@div\@tempa{\textheight}{\dimexpr\ht\pandoc@box+\dp\pandoc@box\relax}%
  \Gscale@div\@tempb{\linewidth}{\wd\pandoc@box}%
  \ifdim\@tempb\p@<\@tempa\p@\let\@tempa\@tempb\fi% select the smaller of both
  \ifdim\@tempa\p@<\p@\scalebox{\@tempa}{\usebox\pandoc@box}%
  \else\usebox{\pandoc@box}%
  \fi%
}
\def\fps@figure{htbp}
\makeatother
\NewDocumentCommand\citeproctext{}{}
\NewDocumentCommand\citeproc{mm}{%
  \begingroup\def\citeproctext{#2}\cite{#1}\endgroup}
\makeatletter
 \let\@cite@ofmt\@firstofone
 \def\@biblabel#1{}
 \def\@cite#1#2{{#1\if@tempswa , #2\fi}}
\makeatother
\newlength{\cslhangindent}
\newlength{\csllabelwidth}
\newenvironment{CSLReferences}[2] % #1 hanging-indent, #2 entry-spacing
 {\begin{list}{}{%
  \setlength{\itemindent}{0pt}
  \setlength{\leftmargin}{0pt}
  \setlength{\parsep}{0pt}
  \ifodd #1
   \setlength{\leftmargin}{\cslhangindent}
   \setlength{\itemindent}{-1\cslhangindent}
  \fi
  \setlength{\itemsep}{#2\baselineskip}}}
 {\end{list}}
\usepackage{calc}

\ifLuaTeX
\usepackage[bidi=basic,shorthands=off]{babel}
\else
\usepackage[bidi=default,shorthands=off]{babel}
\fi
\ifLuaTeX
  \usepackage{selnolig} % disable illegal ligatures
\fi
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{mathtools}
\usepackage{amssymb}
\usepackage{amsthm}
\usepackage{booktabs}
\usepackage{listings}
\usepackage{microtype}
\usepackage{centernot}
\usepackage{newunicodechar}

\ifPDFTeX
  \usepackage{mathrsfs}
  \newunicodechar{α}{\ensuremath{\alpha}}
  \newunicodechar{β}{\ensuremath{\beta}}
  \newunicodechar{γ}{\ensuremath{\gamma}}
  \newunicodechar{δ}{\ensuremath{\delta}}
  \newunicodechar{ε}{\ensuremath{\varepsilon}}
  \newunicodechar{θ}{\ensuremath{\theta}}
  \newunicodechar{λ}{\ensuremath{\lambda}}
  \newunicodechar{μ}{\ensuremath{\mu}}
  \newunicodechar{π}{\ensuremath{\pi}}
  \newunicodechar{σ}{\ensuremath{\sigma}}
  \newunicodechar{ω}{\ensuremath{\omega}}
  \newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
  \newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
  \newunicodechar{ℚ}{\ensuremath{\mathbb{Q}}}
  \newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
  \newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
  \newunicodechar{∞}{\ensuremath{\infty}}
  \newunicodechar{∈}{\ensuremath{\in}}
  \newunicodechar{∅}{\ensuremath{\emptyset}}
  \newunicodechar{⊂}{\ensuremath{\subset}}
  \newunicodechar{⊆}{\ensuremath{\subseteq}}
  \newunicodechar{∩}{\ensuremath{\cap}}
  \newunicodechar{∪}{\ensuremath{\cup}}
  \newunicodechar{≤}{\ensuremath{\leq}}
  \newunicodechar{≥}{\ensuremath{\geq}}
  \newunicodechar{≠}{\ensuremath{\neq}}
  \newunicodechar{→}{\ensuremath{\rightarrow}}
  \newunicodechar{↦}{\ensuremath{\mapsto}}
  \newunicodechar{⇒}{\ensuremath{\Rightarrow}}
  \newunicodechar{⇔}{\ensuremath{\Leftrightarrow}}
  \newunicodechar{−}{\ensuremath{-}}
\fi
\newunicodechar{□}{\ensuremath{\square}}

\newcommand{\rightqedsquare}{%
  \ifhmode
    \unskip\nobreak\hfill\ensuremath{\square}%
  \else
    \noindent\hfill\ensuremath{\square}%
  \fi
}
\newunicodechar{∎}{\rightqedsquare}

\makeatletter
\newcommand{\paperdisplaynext}{%
  \let\paper@savedstartsection\@startsection
  \def\@startsection##1##2##3##4##5##6{%
    \let\@startsection\paper@savedstartsection
    \@tempskipa ##5\relax
    \ifdim\@tempskipa<\z@
      \def\paper@afterskip{.35\baselineskip}%
    \else
      \def\paper@afterskip{##5}%
    \fi
    \@startsection{##1}{##2}{##3}{##4}{\paper@afterskip}{##6}}}

\newcommand{\paperleadspace}{%
  \par\if@nobreak\else
    \addpenalty{\@secpenalty}\addvspace{.5\baselineskip}%
  \fi}
\newcommand{\paperleadin}[1]{%
  \ifvmode\paperleadspace\fi
  \textbf{#1}}
\newcommand{\pandocstatementheading}[1]{%
  \par\if@nobreak\else
    \addpenalty{\@beginparpenalty}%
    \addvspace{.5\baselineskip plus .2\baselineskip minus .2\baselineskip}%
  \fi
  {\normalfont\bfseries #1\par}%
  \nobreak\@afterindenttrue\@afterheading
}
\makeatother
\usepackage{etoolbox}
\newcommand{\pandocabstractheading}{%
  \par\begingroup
    \let\scshape\bfseries
    \section*{\abstractname}%
  \endgroup
  \nobreak\noindent\ignorespaces
}
\makeatletter
\patchcmd{\abstract}
  {\item[\hskip\labelsep\scshape\abstractname.]}
  {\item[]\pandocabstractheading}
  {}%
  {\PackageError{paper-ams-abstract}
     {Unsupported amsart abstract definition}
     {Check the installed class before updating the abstract-heading patch.}}
\makeatother
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} % add URL line breaks if available
\hypersetup{
  pdftitle={When Protection Requires Withdrawal},
  pdfauthor={Lior Isthmus},
  pdflang={en},
  colorlinks=true,
  linkcolor={blue},
  filecolor={Maroon},
  citecolor={blue},
  urlcolor={blue},
  pdfcreator={LaTeX via pandoc}}

\ifXeTeX

\fi
\ifPDFTeX
\pdftrailerid{}
\pdftrailer{/ID [ <b6dca2e113694fd05f9ec1b59efe58af> <b6dca2e113694fd05f9ec1b59efe58af> ]}
\fi
\ifLuaTeX
\pdfvariable trailerid {[ <b6dca2e113694fd05f9ec1b59efe58af> <b6dca2e113694fd05f9ec1b59efe58af> ]}
\fi

\title{When Protection Requires Withdrawal}
\usepackage{etoolbox}
\makeatletter
\providecommand{\subtitle}[1]{% add subtitle to \maketitle
  \apptocmd{\@title}{\par {\large #1 \par}}{}{}
}
\makeatother
\subtitle{\smallskip\normalfont\small\itshape{}Individual agency,
institutional authority and the dispute over Levent Alpöge's Lean
releases}
\author{Lior Isthmus\textsuperscript{1}}
\date{21 December 2026 (v1.1)}

\begin{document}
\begin{abstract}
Could the mathematician who explained a proof have left the work to
someone else? On an odd cycle of readers, either endpoint of an edge can
perform its check. One worker may receive a service allowance. With a
fixed minimum gap between break requests, the number of eligible
allowance holders for each requester determines whether loads can stay
bounded. Their positions determine whether the sharp lower bound is
attainable. For fifteen readers, two departmental rules each preserve
this bound. Together they allow any one break but defeat the recurring
guarantee. All departments may have to commit before a lottery assigns
the work to one. Exact privacy for unused offers can raise the wait from
logarithmic to linear in the number of departments. We find the highest
review rate compatible with refusing a follow-up check and show how an
explanation that saves the substitute one slot restores the full rate.

\setcounter{tocdepth}{1}
\vspace{-1.5\baselineskip}
\addtocontents{toc}{\protect\linespread{0.93}\protect\selectfont}
\end{abstract}
\maketitle

\markboth{\MakeUppercase{Lior Isthmus}}{\MakeUppercase{When Protection Requires Withdrawal}}

\protect\phantomsection\label{sec:title}

\protect\phantomsection\label{sec:abstract}

\tableofcontents

\setcounter{tocdepth}{2}

\footnotetext[1]{Email: \href{mailto:lioristhmus@proton.me}{\nolinkurl{lioristhmus@proton.me}}}
\setcounter{footnote}{1}

\ifdefined\pdfsuppressptexinfo
\pdfsuppressptexinfo=2\relax
\fi
% Keep the link target on the same line as the theorem heading after a page break.
\let\PWstatementheading\pandocstatementheading
\renewcommand{\pandocstatementheading}[1]{\PWstatementheading{\leavevmode#1}}
% Older unicode-math releases map setminus to U+29F5, absent in Latin Modern Math.
\ifXeTeX
  \ifx\setminus⧵\let\setminus\smallsetminus\fi
\fi

\newpage

\protect\phantomsection\label{sec:introduction}

\section{1. Who was supposed to read the
proof?}\label{who-was-supposed-to-read-the-proof}

On 14 December 2026, Daniel Litt described the replacement of names in a
collection of Lean proofs as ``anti-scientific behavior'' by Anthropic
(\citeproc{ref-Kakaes2026}{Kakaes 2026}). Levent Alpöge asked him, ``Do
any models have difficulty with the math?''
(\citeproc{ref-AlpogeReply2026}{Alpöge 2026c}). Seven minutes later Litt
replied, ``I am interested in trying to understand the proofs of these
results'' (\citeproc{ref-LittReply2026}{Litt 2026a}). He asked for an
informal account.\footnote{Dates and times of posts on X are in UTC. The
  titles given to these posts in the bibliography are descriptive. The
  \href{https://x.com/littmath/status/2132604778156785948}{opening
  post}, the replies and Litt's follow-up can be read together in a
  \href{https://xitter.cf/littmath/status/2132604778156785948}{public
  copy of the exchange}.}

The change of subject from \emph{models} to \emph{I} is the starting
point of this paper.

On 7 December Alpöge had announced 41 results, including the \(abc\)
conjecture, which he attributed to himself, an anonymous collaborator
and Claude. On 12 December he sent Andrew Sutherland Lean files in which
a reader might encounter a name like \texttt{lemma\ w230929.v036057}
(\citeproc{ref-Kakaes2026}{Kakaes 2026}). Alpöge said that automatically
replacing names had allowed him to send the files quickly
(\citeproc{ref-AlpogeReply2026}{Alpöge 2026c}).

To prepare a readable edition, Sutherland worked with Claude Code. His
report records 2,193 individual naming decisions and a dictionary
mapping 282,317 codes to words. He verified all 41 published Lean
statements by checking 59 theorems in 56 proof files. Whether the formal
statements expressed the intended mathematics remained a separate
question (\citeproc{ref-Sutherland2026}{Sutherland 2026c}). On which
date did the proof become available to someone trying to do what Litt
asked?

Robin Zhang faced a related choice. In a preliminary note dated 22
November on the proposed proof of the generalized Riemann hypothesis, he
objects to mathematicians supplying unpaid labor to AI companies. He
then explains why he spent 20 November rewriting an AI-generated account
of the argument. He wanted to trace the ideas back to the people who
deserved credit for them. He left open how faithfully the account
followed the Lean code (\citeproc{ref-Zhang2026}{Zhang 2026, 1--2}).

Imagine a reader who finds a missing reference on the evening before her
group circulates its notes. She stays late to verify the identification.
In one group a second reader had agreed to do this if she left. In
another, everyone expected her to stay.

The bibliography is identical. The difference becomes observable on the
evening she leaves.

\newpage

\protect\phantomsection\label{sec:refusal}

\subsection{1.1. What would it mean to
refuse?}\label{what-would-it-mean-to-refuse}

On 15 December the Advisory Group on Mathematics and Artificial
Intelligence (\citeproc{ref-AGMAI2026}{2026b}) asked Anthropic for
readable source, explanations and an account of the resources used. The
following day Álvaro Lozano-Robledo asked mathematicians to stop
collaborating with Alpöge. He also called on the Lean community to
decline to process code he considered deliberately obscured. He called
attention to graduate students and postdocs still working in an area
when Alpöge announced a result (\citeproc{ref-Lozano2026}{Lozano-Robledo
2026}). Alexander Gamburd endorsed the demand for readable proofs and
declined to sign a condemnation of a colleague by name
(\citeproc{ref-Gamburd2026}{Gamburd 2026}).

A reader can decline to help a laboratory, decline to let a
predecessor's contribution go unacknowledged, or decline to sign a
protest against a colleague. The second refusal can supply precisely the
labor withheld by the first. If future authors come to rely on that
labor, a conscientious objection can help sustain the practice that
provoked it. Whether anyone came to rely on such work is an empirical
question. We ask when the rules leave no one else to do it.

Alpöge had publicly explained his decision to keep a paper out of
journals two years earlier (\citeproc{ref-AlpogeQuadrics2024}{Alpöge
2024}). In November he undertook to explain the proposed proof of the
Riemann hypothesis while acknowledging how much he still had to learn
(\citeproc{ref-AlpogeRemark2026}{Alpöge 2026b, 1--2}). A reader can
share his objections to journals and still want to know who will write
the exposition.

The question also runs in the other direction. A laboratory might owe
the public an account of a proof produced with its resources. Does
Alpöge personally owe every critic an immediate reply? A community could
demand that the work cease to depend on a single person while addressing
every demand to him.

\paperleadin{{\textbf{Update, 21 December 2026.}}} On 18 December, Litt
stood by his criticism of the obfuscated proofs and urged Lozano-Robledo
to take down the petition (\citeproc{ref-LittPetition2026}{Litt 2026c}).
Later that day Alpöge apologized for the state of the Lean files he had
sent Sutherland. His aim, he wrote, was to advance human understanding
of mathematics, and he had fallen short. He stood by the decision to
give safety priority (\citeproc{ref-AlpogeExplanation2026}{Alpöge
2026a}).

Sutherland agreed to verify the proofs
(\citeproc{ref-Howlett2026}{Howlett 2026}). He now recommends the
shorter version Luke Sernau prepared with Claude
(\citeproc{ref-Sernau2026}{Sernau 2026}). In Sutherland's edition,
different statements in different namespaces sometimes share a name. He
plans to leave those names as they are
(\citeproc{ref-SutherlandNames2026}{Sutherland 2026a}).

In a report updated on 20 December, Sutherland showed how to derive 36
of the 41 published Lean statements and four others from the theorems in
the shorter version (\citeproc{ref-SutherlandBridges2026}{Sutherland
2026b}). Does agreeing to verify a proof also mean agreeing to make it
readable?

\newpage

Return to the reader who stayed late. For an hour her adversary is a
pair of empty brackets. If she can put a name between them before the
notes go out, the right person will get credit. She finds the paper,
checks the argument and supplies the name.

What keeps her at her desk now is the thought that it could happen
again. She adds a sentence to her message to the group.

\emph{Before we circulate the notes tomorrow morning, a second reader
must check every attribution.}

Down the hall the second reader is putting on her coat.

\protect\phantomsection\label{sec:obligation}

\subsection{1.2. What can be inferred from a willing
reader?}\label{what-can-be-inferred-from-a-willing-reader}

We take the reader at her word when she says she wanted to stay. Whether
the group could have let her go is a question about other people's
options. To make that question observable in a model, we keep the task,
the people and their preferences fixed and change the rule for finding
cover.

The distinction appears already with fifteen readers. In
\hyperref[sec:two]{§3.1}, two departments decide whom to spare. A reader
who belongs to neither department inherits the work.
\hyperref[thm:permissions]{Theorem 3.1} explains how a group can grant
any one request today and still be unable to promise the same relief
every fifth round.

Who can reserve a colleague's time? \hyperref[thm:commitment]{Theorem
4.1} shows that every department may have to sign an agreement even when
a single department supplies all the registrations. Who knows whose time
is available? In \hyperref[sec:lastquestion]{§5} a coordinator must
choose a start date and a list of names on the strength of private
offers. We distinguish the cost of eliciting those offers from the cost
of concealing unused ones. Finally, the reader takes the shift, answers
a question and learns that there is another.
\hyperref[thm:followup]{Theorem 6.1} gives the cost of letting her
decline it.

The example is invented. We assign no vertex, preference or load to a
participant in the dispute. The dispute suggests a choice of what to
hold fixed. A model that starts with a given quantity of work due
tomorrow has already assigned someone the power to decide that tomorrow
matters. We return to that decision in \hyperref[sec:discussion]{§7}.

\newpage

\protect\phantomsection\label{sec:public}

\section{2. When would a reader choose to
work?}\label{when-would-a-reader-choose-to-work}

A cycle lets us trace a single refusal through local substitutions.
Arrange \(n=2k+1\) readers, \(k\ge1\), on a directed cycle. Label them
\(0,\ldots,n-1\) in clockwise order and take indices modulo \(n\).
Reader \(i\) cares about a check that either \(i\) or \(i-1\) can
perform. Call a roster \emph{safe} if every check has at least one of
its two readers at work. Each round, readers see the roster and the
offers of compensation. Each chooses work or a break, taking the others'
actions as given. A deviation triggers no reassignment.

On an even cycle, readers can alternate work and rest all the way
around. On an odd cycle the last pair breaks the pattern. If every check
is to be covered, somewhere two neighbors must both work. What gives the
second one a reason to stay?

Work costs \(1/2\). Taking a break costs one if the predecessor also
takes a break and zero otherwise. The group can offer at most one reader
a \emph{service allowance} each round, worth more than \(1/2\) and
payable only for working. For example, the department may count the
shift towards a service requirement. This allowance concerns the use of
a reader's time. Scholarly attribution concerns whose ideas entered the
proof.

Each reader minimizes the current cost net of the allowance. A reader
whose predecessor is away strictly prefers to work. A reader whose
predecessor works strictly prefers a break unless offered the allowance.
We seek a safe roster in which every action is individually optimal. We
call a worker's shift \emph{covered} if the predecessor also works, so
that the worker's own check would be done even in their absence.

In a safe roster no two readers on break are adjacent. Let \(z\) be the
number on break. Exactly \(z\) workers have a predecessor on break. The
other \(n-2z\) need an allowance. This number is positive and odd, so
even a budget of two allowances would permit only one such worker. Thus
\(z=k\). Denote the unique covered worker by \(e\). Alternation along
the remaining edges gives the break set \[
Z_e=\{e+1,e+3,\ldots,e+2k-1\}\pmod n.
\] Conversely, paying \(e\) makes work strictly optimal for \(e\). The
remaining readers alternate between rest and work in order from \(e+1\),
each acting optimally. Thus choosing the allowance holder specifies the
entire roster. If \(i\) wants a break, the possible names form \[
E_i=\{i-1,i-3,\ldots,i-(2k-1)\}\pmod n.
\] The person receiving the allowance may be several places away from
\(i\). A local substitution can change who covers whom around the cycle.

\protect\phantomsection\label{sec:capacity}

\subsection{2.1. The promise}\label{the-promise}

Rounds are indexed by \(t=0,1,\ldots\). Let \(X_i(t)\) be reader \(i\)'s
load at the start of round \(t\) and let \(y_i(t)\) equal one for a
break and zero for work. All loads start at zero. Work adds \(k\), and a
break removes up to \(k+1\). Unused recovery is lost. Thus \[
X_i(t+1)=[X_i(t)+k-ny_i(t)]_+,\qquad [x]_+=\max(x,0).
\] If \(b_i(I)\) counts breaks on an interval \(I\) of consecutive
rounds, iteration of the update gives \[
X_i(T)=\max_{0\le s\le T}\{k(T-s)-n b_i([s,T))\}.
\] The capacity \(B\) bounds each load at all times. It measures the
ability to keep working under the specified recovery rule. A policy
fails at the first overload. The load bound constrains the coordinator.
Readers still compare only current costs.

The \(k+1\) workers gain exactly as much load as the \(k\) breaks can
remove. Raising \(B\) lets readers carry more load between rounds.
Raising the recovery per break changes the balance, as we will see in
\hyperref[sec:slack]{§3.3}.

Without requests, give reader \(i\) phase \([ki]_n\), where brackets
with subscript \(n\) denote least nonnegative residues. Advance each
phase by \(k\) per turn and give a break when it wraps, at starting
phases \(k+1,\ldots,2k\). Two adjacent phases differ by \(k\) modulo
\(n\), so their rest intervals are disjoint. As \(\gcd(k,n)=1\), exactly
\(k\) readers rest. These auxiliary loads follow the update exactly and
dominate the true loads from zero. The allowance holder moves by one
position per round. This \emph{rotation} uses capacity \(2k\), which is
necessary since at least one reader works in both of any two consecutive
rounds.

A request entitles one reader to a break in the current round. The first
request may come in any round. After a request at \(t\), anyone may ask
at \(t+g\) or later, for a fixed finite integer \(g\ge3\). Names and
dates may depend on the past. On ordinary dates any \(e\) is eligible.
When \(i\) asks, only a member of the authorized set
\(A_i\subseteq E_i\) can take the covered shift. For instance, emergency
cover may require approval from the worker's home department.

A policy is \emph{causal} if its choice of \(e\) uses only the history
through today's request, including whether anyone asked today. Let
\(B^*(A,g)\) be the least capacity at which one causal policy can honor
every legal sequence, or \(\infty\) if no finite bound suffices.

In units of \(n\), each reader's load grows by \(k/n\) per round and a
break removes up to one unit. This is a constrained version of the
fixed-rate cup game (\citeproc{ref-Kuszmaul2022}{Kuszmaul 2022}). The
readers on break must form an independent set of maximum size on the
cycle, and a request further restricts which sets are available. For
perpetual scheduling over independence systems with a reset to zero, see
Mendoza-Cadena et al. (\citeproc{ref-Mendoza2026}{2026}).

\newpage

\protect\phantomsection\label{sec:main}

\section{3. When two protections cancel a
right}\label{when-two-protections-cancel-a-right}

For a set of names \(A_i\), let \(\ell_i\) be the largest clockwise
distance between successive names around the cycle. A singleton has
distance \(n\) and the empty set has distance \(\infty\). Thus
\(\ell_i\le g\) means that every \(g\) consecutive positions contain an
eligible name.

\pandocstatementheading{\protect\phantomsection\label{thm:permissions}Theorem 3.1 (Eligibility and recurring relief).}

In the public model of \hyperref[sec:public]{§2}, suppose every reader
may ask and requests are separated by at least \(g\) rounds. Then \[
\begin{aligned}
B^*(A,g)<\infty
&\quad\Longleftrightarrow\quad g|A_i|\ge n\quad\text{for every }i,\\
B^*(A,g)=4k+1
&\quad\Longleftrightarrow\quad \ell_i\le g\quad\text{for every }i.
\end{aligned}
\] With all readers entitled to ask, every finite value lies between
\(4k+1\) and \(4k(k+1)\). If only a subset may ask, the first
equivalence still holds with the count test restricted to that subset.
In particular, failure of the count for one reader rules out the
guarantee even if that reader is the only person who can ask.

\protect\phantomsection\label{sec:two}

\subsection{3.1. Fifteen readers}\label{fifteen-readers}

Let \(n=15\) and \(g=5\). Two departments have members at the following
positions. \[
U=\{0,1,5,6,10,11\},\qquad V=\{2,3,7,8,12,13\}.
\] Each department proposes to keep its members out of the pool for the
covered shift when somebody requests a break. A member may still request
a break and still works when personally needed. The remaining three
readers have no such restriction. In the absence of requests, all four
regimes below can produce exactly the same roster, allowances and
workloads.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}lcc@{}}
\toprule\noalign{}
Rules adopted & Eligible names per request & Least capacity at
\(g=5\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Neither & 7 & 29 \\
\(U\) alone & 4 or 5 & 29 \\
\(V\) alone & 4 or 5 & 29 \\
Both & 1 or 2 & No finite capacity \\
\end{longtable}
}

To see why either department can act alone, look at any five consecutive
positions. For each requester, the initially eligible positions in
\(E_i\) have successive gaps two except for one gap of three. A window
with a single hit would require the two gaps on its sides to sum to at
least six. They sum to at most five. Thus the window has at least two
hits. If there are exactly two, their distance is two or three. Either
department removes two positions whose separation within the window is
one or four, so it cannot remove both hits.

\newpage

With both rules the only possible names are \(4,9,14\)
(\hyperref[top:allowance-cycle]{Figure 1}). The group can grant reader
\(1\) a break today. Neither department has asked reader \(9\) to take
the covered shift. Yet their decisions leave \(9\) as the only eligible
allowance holder whenever \(1\) asks.

\protect\phantomsection\label{top:allowance-cycle}

\begin{figure}
\centering
\includegraphics[width=1\linewidth,height=\textheight,keepaspectratio,alt={Reader 1 asks for a break. Filled symbols mark the eligible allowance holders. Under both rules 9 receives the allowance while 0 covers the check for 1. The capacity B\^{}* assumes that anyone may ask, with g=5.}]{figures/allowance-cycle.pdf}
\caption{Reader \(1\) asks for a break. Filled symbols mark the eligible
allowance holders. Under both rules \(9\) receives the allowance while
\(0\) covers the check for \(1\). The capacity \(B^*\) assumes that
anyone may ask, with \(g=5\).}\label{fig:allowance-cycle}
\end{figure}

To grant that break every fifth round would require \(9\) to take the
covered shift at least one fifth of the time. Yet any bounded policy
must give each reader this shift exactly one fifteenth of the time in
the limit, as \hyperref[sec:proof]{§3.2} shows. Even readers with two
available names fall short. Every reader loses the standing guarantee.

Any single request remains possible at capacity 29. Move the next
eligible name to the front of the rotation, as in the proof below.
Spacing requests fifteen rounds apart therefore restores the guarantee
at 29. Reader \(1\)'s singleton makes this spacing necessary at any
finite capacity.

Keep the five-round spacing and negotiate exceptions. To restore the
guarantee for every reader at some finite capacity, four additional
names are necessary and sufficient. Each reader needs three eligible
names and each name serves seven readers, so the pool needs at least
\(\lceil45/7\rceil=7\) names. Adding \(0,1,2,3\) gives a pool with odd
cyclic gaps \(1,1,1,1,5,5,1\), hence three or four choices per request
by \hyperref[sec:coalition]{Appendix A.2}.

At capacity 29 the minimum rises to six additional names. Each
five-position window needs three names, since two break sets cover at
most fourteen readers. Three disjoint windows require nine names.
Lifting either restriction attains nine. To share the concession
equally, add \(\{0,5,10\}\) from \(U\) and \(\{3,8,13\}\) from \(V\).
Only residues one and two remain barred, so the same window argument
applies.

These are the only three ways to restore the original guarantee with six
names. There are thirty ways to restore it at some finite capacity with
four, by \hyperref[sec:coalition]{Appendix A.2}. In particular, three
volunteers from each department suffice at 29 only if they are the right
three. A head count alone cannot settle the negotiation.

For any number \(a\ge2\) of departments and any odd \(r\ge3\),
\hyperref[sec:obstructions]{Appendix A} constructs a cycle of
\(r(2a+1)\) readers with requests spaced by at least \(2a+1\) rounds.
Every proper subcollection of the rules preserves the minimum capacity.
All the rules together defeat the recurring promise even to a single
reader. Restoring the guarantee for all readers at some finite capacity
takes \(r+1\) exceptions. At the minimum capacity it takes \(2r\), and
there are exactly \(a(a+1)/2\) ways to choose them.

\protect\phantomsection\label{sec:proof}

\paperdisplaynext

\subsection{3.2. Why the two tests
differ}\label{why-the-two-tests-differ}

\emph{Proof of Theorem 3.1.} We first count how often each reader must
receive the allowance under any bounded policy. We then show that
balancing these counts suffices for a finite bound. At the smallest
possible capacity the loads leave less freedom, and the order of the
names matters.

\paperleadin{{\textbf{Frequency.}}} Write \(b_i\) for reader \(i\)'s
number of breaks in the first \(T\) rounds. The interval formula in
\hyperref[sec:capacity]{§2.1} gives \(b_i\ge(kT-B)/n\). Since
\(\sum_i b_i=kT\), summing the lower bounds for the other readers gives
\(b_i\le(kT+(n-1)B)/n\). Thus \(b_i=kT/n+O(1)\) for fixed \(n,B\). The
number of times \(e\) receives the allowance is \[
N_e(T)=T-b_{e-1}-b_e=T/n+O(1).
\] Indeed, the endpoints of the edge \((e-1,e)\) never rest together.
They both work precisely when \(e\) receives the allowance. Repeating a
request for \(i\) every \(g\) rounds requires
\(\sum_{e\in A_i}N_e(T)\ge T/g-O(1)\). This proves the count bound.

\paperleadin{{\textbf{Balancing.}}} Put \(c=\lceil n/g\rceil\). When a
reader asks, choose a least-used eligible name. On every other date
choose a least-used name overall. Break ties by a fixed order. Counts
include ordinary dates and start at zero. If every allowed request has
at least \(c\) eligible names, the range of the counts never exceeds
two.

Suppose the range first reaches three when a count rises from \(h+2\) to
\(h+3\) while the minimum is \(h\). This is a request and at least \(c\)
counts have already reached \(h+2\). Look back to the first time any
count reached \(h+2\). Immediately after that step the minimum was
\(h\), by the earlier range bound and monotonicity of the minimum. That
step was a request, with at least \(c\) counts already at \(h+1\) or
above just before it. At most \(n-c\) counts were left at \(h\).

The minimum stays \(h\) up to the offending step. Each of the first
\(c\) distinct rises to \(h+2\) therefore required a request. Each was
followed by at least \(g-1\) ordinary turns before the offending step.
Those turns remove all the remaining minima since \(c(g-1)\ge n-c\).
This contradiction proves the range bound.

Subtracting two prefix counts shows that on any interval the counts of
any two names differ by at most four. Denote these interval counts by
\(N_e(I)\). Reader \(i\) rests exactly on the \(k\) names in \(E_i\), so
\[
k|I|-n b_i(I)=
\sum_{a\in E_i}\sum_{b\notin E_i}\bigl(N_b(I)-N_a(I)\bigr)
\le4k(k+1).
\] The interval formula proves sufficiency, including for a restricted
set of requesters.

\paperleadin{{\textbf{Minimum capacity.}}} Now allow every reader to
ask. In every round the nominal increments sum to zero, so the total
load increases by exactly the unused recovery. Under a successful policy
there is a reachable history of maximum total load, by integrality and
boundedness. No continuation from this history can waste recovery.

Whenever a request is permitted after that history, every starting load
must lie in \([k+1,B-k]\). A lower load would waste recovery if its
owner asked. A higher load would exceed capacity if a neighbor asked and
forced the owner to work. Continue without requests. Eventually every
round qualifies. Each load advances by \(k\) modulo \(n\) with no loss
of recovery. Since \(\gcd(k,n)=1\), it visits all residues. The interval
must therefore contain at least \(n\) integers, which gives
\(B\ge4k+1\).

\paperleadin{{\textbf{Placement.}}} Suppose \(B=4k+1\). Subtract \(k+1\)
from each load on this quiet tail to obtain phases in \([0,2k]\). To
stay in this interval a reader must work at phases \(0,\ldots,k\) and
rest at phases \(k+1,\ldots,2k\). Neighboring phases advance together
through all residues. Their two cyclic intervals of \(k\) resting phases
must be disjoint, so their offset is either \(k\) or
\(k+1\equiv-k\pmod n\).

Write the successive offsets around the cycle as \(\varepsilon_i k\)
modulo \(n\), with \(\varepsilon_i\in\{-1,1\}\). Their sum vanishes
modulo \(n\), so \(n\) divides \(\sum_i\varepsilon_i\). This sum of
\(n\) signs is odd and has absolute value at most \(n\). Thus all signs
agree. Advancing time by one round now shifts the phase pattern by one
vertex in a fixed direction. The allowance holder follows the same
rotation.

From any date \(t\) on this tail, compare the reference play to a
request at \(t\) followed by silence. At \(t+g\) the loads are again in
the same interval of \(n\) consecutive integers and agree modulo \(n\)
with the reference loads. Hence they agree exactly. As there was no
unused recovery, this fixes each reader's number of breaks over the
intervening \(g\) rounds. The edge identity for \(N_e\) fixes the
multiset of allowance holders too. To serve reader \(i\) at \(t\), the
first name must therefore belong to \(A_i\) and occur in the reference
rounds \(t,\ldots,t+g-1\). As \(t\) varies these are all cyclic windows,
in either orientation.

Conversely, assume the window condition. Follow the rotation in
\hyperref[sec:capacity]{§2.1} with auxiliary loads \(k+1\) plus the
phases. On a request, move an eligible name from the next \(g\)
positions to the front, preserving the order of the others. Until the
paths rejoin, the auxiliary load after \(s\) steps is the original load
after \(s-1\) steps plus the moved increment. It lies in \[
[k+1,3k+1]+\{-(k+1),k\}\subseteq[0,4k+1].
\] These updates stay nonnegative even before reflection. Once the
displaced names have been used, each coordinate has received the same
increments as in the reference play. The paths rejoin before another
request is possible. By monotonicity, the auxiliary loads bound the true
loads from zero. ∎

What changes if \(U\) replaces just one volunteer? In
\hyperref[top:registration-window]{Figure 2}, \(V\) supplies
\(\{3,8,13\}\) in both rows. The seven names \(\{0,3,4,9,10,13,14\}\)
belong to both pools. Their cyclic gaps \(3,1,5,1,3,1,1\) are all odd,
so these seven names alone suffice at some finite capacity by
\hyperref[sec:coalition]{Appendix A.2}.

\protect\phantomsection\label{top:registration-window}

\begin{figure}
\centering
\includegraphics[width=1\linewidth,height=\textheight,keepaspectratio,alt={Five eligible holders for reader 1 in each row. Filled dots mark A\_1 in cyclic order. Replacing 11 by 5 puts a holder in the shaded window and reduces the largest gap from six to four.}]{figures/registration-window.pdf}
\caption{Five eligible holders for reader \(1\) in each row. Filled dots
mark \(A_1\) in cyclic order. Replacing \(11\) by \(5\) puts a holder in
the shaded window and reduces the largest gap from six to
four.}\label{fig:registration-window}
\end{figure}

In the first row, positions \(4\) through \(8\) miss \(A_1\) altogether,
so \(B^*>29\). In the second, the barred positions have residues one and
two modulo five. The window argument in \hyperref[sec:two]{§3.1} now
applies to every requester, giving \(B^*=29\).

\protect\phantomsection\label{sec:slack}

\subsection{3.3. Would a little more recovery
suffice?}\label{would-a-little-more-recovery-suffice}

Keep both departmental rules and the five-round spacing of
\hyperref[sec:two]{§3.1}. Work still adds seven units. A break now
removes up to \(R\) units, where \(R\ge8\). Write \(B_R^*\) for the
least capacity when everyone may ask. Then \[
B_R^*<\infty \quad\Longleftrightarrow\quad R\ge10.5,
\qquad B_{10.5}^*=24.5.
\] With bounded loads each reader needs at least \(7T/(7+R)-O(1)\)
breaks in \(T\) rounds. If reader \(1\) asks every fifth round, the edge
shared by \(8\) and \(9\) gives \[
T/5-O(1)\le N_9(T)=T-b_8-b_9\le T\left(1-\frac{14}{7+R}\right)+O(1).
\] This forces \(R\ge10.5\). At equality, measure load in units of
\(3.5\). Work adds two and a break removes up to three. At every date
when a request is possible, we keep the loads bounded coordinatewise by
a rotation or reflection of \[
h=(3,5,3,5,3,5,3,5,3,5,3,5,2,4,1).
\] Use coordinates in which the bound is \(h\), with indices modulo 15.
Rotating the readers by a given amount shifts the break-set labels by
that amount. Reflecting readers by \(i\mapsto c-i\) sends \(Z_e\) to
\(Z_{c+1-e}\). If nobody asks, use label \(0\) for one round. The
updated load at \(i\) is at most \(h_{i+1}\). The inequality can be
strict, as at \(i=1\), where \(5-3<3\).

On a request, first choose an eligible holder among \(4,9,14\) in the
original numbering. The eligibility rule stays fixed when we change
coordinates. Let \(e\) be the label of that holder's break set in the
current coordinates. The next four rounds are free of requests. Use the
corresponding row, translating each label back to the original roster.

{\def\LTcaptype{none} % do not increment counter
\begin{longtable}[]{@{}llc@{}}
\toprule\noalign{}
First label \(e\) & Five successive labels & Final bound at \(i\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0\) or \(2\) & \(e,e+1,e+2,e+3,e+4\) & \(h_{10-i}\) \\
\(1\) or \(3\) & \(e,0,e+1,e+2,e+3\) & \(h_{10-i}\) \\
Even \(e\ge4\) & \(e,0,3,2,1\) & \(h_i\) \\
Odd \(e\ge5\) & \(e,4,3,2,1\) & \(h_i\) \\
\end{longtable}
}

For example, in the original coordinates reader \(1\) forces holder
\(9\). Starting at the bound \(h\), the loads of readers \(8\) and \(9\)
under the last row are \[
(3,5)\to(5,7)\to(7,4)\to(4,6)\to(6,3)\to(3,5).
\] For all fifteen choices of \(e\), substitution of each successive
label \(j\) into \(x_i\mapsto[x_i+2-5\cdot\mathbf{1}_{\{i\in Z_j\}}]_+\)
gives the displayed bounds. No intermediate load exceeds seven. By
monotonicity every row works from any vector bounded by \(h\), including
zero. Each final bound is again a rotation or reflection of \(h\), so we
can repeat the construction at capacity \(7\cdot3.5=24.5\). Larger
recovery only helps.

\hyperref[sec:recovery-minimum]{Appendix A.3} rules out every smaller
capacity by an exact finite computation. Both departments still bar
their members from emergency cover. At \(R=8\) no finite capacity lets
the group grant even reader \(1\) a break every fifth round. At
\(R=10.5\) the group can honor every legal request at capacity \(24.5\).

\protect\phantomsection\label{sec:departments}

\section{4. Who may change their mind?}\label{who-may-change-their-mind}

Return to the recovery rule of \hyperref[sec:capacity]{§2.1}. Each break
removes up to \(k+1\) units. By \hyperref[sec:proof]{§3.2}, every
sustainable policy gives each reader the same long-run frequency of
receiving the allowance.

A department can register a member for emergency cover by reserving time
in its teaching budget. The cost falls due even if the phone never
rings. Registration permits the allowance on request dates. The reader
still decides whether to work.

Organizational identity can shape what a person counts as part of the
job (\citeproc{ref-AkerlofKranton2005}{Akerlof and Kranton 2005}).
Several principals may have claims on the same person's effort
(\citeproc{ref-BernheimWhinston1986}{Bernheim and Whinston 1986}). Here
a department can change the offer that makes a shift worth taking while
the reader's preferences stay fixed.

\newpage

\protect\phantomsection\label{sec:registration}

\subsection{4.1. A negotiation over six
names}\label{a-negotiation-over-six-names}

Call a registration successful if it restores the guarantee at
\(B=4k+1\). Readers outside the departments remain available for the
allowance whenever they belong to \(E_i\) for the current requester
\(i\). Department \(j\) chooses any subset \(S_j\) of its members. Its
value for success is \(v_j>0\), its cost is one per name, and its payoff
is \[
u_j(S)=v_j\mathbf{1}_{\{\text{success}\}}-|S_j|.
\] Choices are simultaneous, without transfers. In
\hyperref[sec:two]{§3.1}, if each department can register everyone or
nobody, one department alone can supply all six names. When both value
success above six, they face a volunteer's dilemma
(\citeproc{ref-Diekmann1985}{Diekmann 1985}). Exactly one volunteers in
each pure equilibrium.

Now allow individual names. The minimum lists divide the six
registrations between the departments as \((0,6),(3,3)\) or \((6,0)\).
At values \((3.5,3.5)\) the particular three--three list in
\hyperref[sec:two]{§3.1} is an equilibrium. If either department
supplies fewer than three names while the other supplies three, the
guarantee fails. Zero registration is also an equilibrium.

At \((4.5,2.5)\) the total value is unchanged. Registering nobody
guarantees at least zero, so paying for more than \(\lfloor v_j\rfloor\)
names is strictly dominated. Together the departments can just afford
six registrations, but no successful list splits four to two. Every
combination of undominated actions therefore fails. Against any mixture
of the other department's undominated actions, registering nobody is the
unique best response. Neither has voted against breaks. Reader \(9\)
faces the last row of the table in \hyperref[sec:two]{§3.1}.

If the departments could commit in advance, both would sign a binding
agreement before a draw giving the entire assignment to \(U\) with
probability \(2/3\) and to \(V\) otherwise. The expected costs are \(4\)
and \(2\), so each gains \(1/2\) in expectation. After the draw the
selected department would prefer to withdraw. Who has to give up that
last opportunity to say no?

\protect\phantomsection\label{sec:signing}

\subsection{4.2. How many signatures are
necessary?}\label{how-many-signatures-are-necessary}

Use \(a\ge2\) departments, an odd integer \(r\ge3\), \(g=2a+1\) and
\(n=rg\). Department \(j\) has the \(2r\) readers in residue classes
\(2j,2j+1\) modulo \(g\), for \(0\le j<a\). The \(r\) readers in class
\(g-1\) need no departmental approval. On a request by \(i\), intersect
\(E_i\) with the union of these readers and the registered names. Take a
finite public lottery over lists, drawn once before the first round. The
guarantee must hold for every draw.

The organizer chooses which departments must sign before the draw. Each
\emph{signer} commits to its prescribed list in every outcome. If anyone
asked to sign declines, the agreement is canceled and all departments
receive zero. Risk-neutral signers therefore require nonnegative
expected payoffs. Nonsigners choose after the draw, taking signers'
lists as fixed. Their prescribed actions must form a Nash equilibrium at
that stage. The agreement binds departmental budgets. Readers retain
their shift decisions and the right to ask for a break.

\pandocstatementheading{\protect\phantomsection\label{thm:commitment}Theorem 4.1 (Advance commitment).}

With all departments signing, a successful agreement exists exactly when
\(\sum_j v_j\ge2r\). For every odd \(a=r\ge3\), give each department
value \(2+\epsilon\) with \(0<\epsilon<1/(a-1)\). Then every department
must sign for a successful agreement, although one department can supply
every name on each draw and all departments can gain strictly in
expectation. Without commitment the unique equilibrium, even allowing
mixing, is zero registration.

\emph{Proof.} Every successful draw costs at least \(2r\) by
\hyperref[sec:coalition]{Appendix A.2}. Conversely, if the total value
covers \(2r\), take \(p_j=v_j/\sum_h v_h\). Then \(2rp_j\le v_j\). On
outcome \(j\) register that entire department. Every such outcome
succeeds by \hyperref[sec:many]{Appendix A.1}.

In the equal-value case each nonsigner can afford at most two names
after the draw. Suppose \(m<a\) departments sign. On a minimum list each
contributing department supplies at least \(r=a\) names by
\hyperref[sec:coalition]{Appendix A.2}, so signers alone must supply all
\(2a\). On any larger list signers must supply at least
\(2a+1-2(a-m)=2m+1\). Since \(m\epsilon<1\) and \(m\le a-1\), both
bounds exceed \(m(2+\epsilon)\) on every draw. This contradicts the sum
of the signers' participation constraints. For \(m=0\) this also
excludes success under mixing, since every action costing more than two
is strictly dominated. Paying anything for certain failure loses to
registering nobody. When all sign, the uniform lottery costs each two in
expectation. ∎

Consider a department that pays nothing in the realized draw. Its
signature was still indispensable. The interval of values for which this
argument forces unanimity shrinks as the number of departments grows.

\protect\phantomsection\label{sec:lastquestion}

\section{5. What can a refusal tell
us?}\label{what-can-a-refusal-tell-us}

\protect\phantomsection\label{sec:why}

\subsection{5.1. How long can we wait without asking
why?}\label{how-long-can-we-wait-without-asking-why}

Return to the fifteen readers. One department says that it cannot
release anybody. It may have made a prior commitment. It may have
noticed that the other department will now have to pay for six
registrations. Suppose the group would like to honor the refusal without
investigating the difference.

For the general problem keep the departments, outside readers and
spacing of \hyperref[sec:signing]{§4.2}. Each department privately knows
whom it can release. Departments report simultaneously to a coordinator
without giving reasons. A department may offer only names it can supply
and must honor any selection from its offer. In the whole-department
model availability and offers are all or nothing. In the individual
model a department may offer any subset of its available names.

If the offers suffice for the guarantee at \(4k+1\), the coordinator
must choose a successful list \(S\) from the offers and announce it
together with a common start date \(T\in\{0,\ldots,H\}\). Otherwise
there is no agreement and everyone gets zero. The wait precedes the
guarantee. Once it starts, every permitted request must be honored
immediately. The departments have common value \(v=4r\) and discount
factor \(0<\delta<1\). Department \(j\) receives \[
\delta^T(v-|S_j|),
\] where \(S_j\) is its part of the list. Registration costs fall due at
the start. There are no transfers. A lottery after reports must satisfy
\emph{truthfulness in expectation}. For every fixed profile of reports
by the other departments, hiding names cannot improve a department's
expected payoff. The deadline holds on every draw. Indifference is
allowed. The calculation concerns incentives to tell the truth. It
cannot tell us whether anyone did.

Private information about which assignments are possible also arises in
the model of Dughmi and Ghosh (\citeproc{ref-DughmiGhosh2011}{2011}). In
the public project studied by Guo et al. (\citeproc{ref-Guo2023}{2023}),
participants may receive access on different dates. Here all readers
wait for the same date. Some have no say in the reports.

With two departments and \(r=3\), each values the guarantee at twelve.
If both are available, at least six names are needed. Together they can
earn at most eighteen. Each can secure at least \(12\delta^H\) by
claiming to have nobody available. Thus \[
24\delta^H\le18.
\] This is sharp. If both offer everyone, start immediately and choose
one department by a fair coin to supply six people. If only one offers
everyone, have that department supply all six at \(H\). Neither
department can improve on nine by hiding when both are available, and
the sole supplier would lose a positive payoff by hiding. At
\(\delta=0.9\) the least \(H\) is three. Even when each department can
omit any combination of individual names, three still suffices.
\hyperref[sec:twooffers]{Appendix C.2} gives the different lottery
required in that case.

With many departments the distinction matters. Write
\(H_{\mathrm{whole}}\) and \(H_{\mathrm{ind}}\) for the least worst-case
waits. For fixed \(r,\delta\), \hyperref[thm:delay]{Theorem C.1} gives
\[
\lim_{a\to\infty}\frac{H_{\mathrm{ind}}}{H_{\mathrm{whole}}}=2-\frac1r.
\] The ratio has a combinatorial meaning. For sufficiently many
departments, \(4r-2\) is the largest size of a successful list from
which no name can be dropped. The smallest such list has size \(2r\).
The names a department can release matter even when it never has to
explain why the others are unavailable.

In the lottery over two whole departments, the wait falls precisely on
the case in which one department may have told the truth about an
impossible burden. Reader \(9\) waits too. We have made it possible to
accept a refusal without asking for evidence. We have also made someone
else pay for that courtesy.

\protect\phantomsection\label{sec:trace}

\subsection{5.2. The colleague whose offer went
unused}\label{the-colleague-whose-offer-went-unused}

Suppose a department privately offered a reader's name. She was left off
the final list. Could someone looking at the other names and the date
tell whether hers had ever been offered?

In the individual model, hold every other offer fixed, including those
from her own department. Compare the distribution of the public list and
date, conditional on her name being absent from the list, with their
distribution had her name never been offered. Require the two
distributions to agree whenever the conditioning event has positive
probability. Require also that each registered name be necessary on the
chosen list. This prevents the coordinator from adding a name merely to
put it on the record.

For fixed \(r,\delta\), exact agreement raises the least worst-case wait
from logarithmic to linear in the number of departments. Any fixed
positive tolerance in total variation brings the wait back to
logarithmic order. \hyperref[thm:erasure]{Theorem D.1} proves both
statements. Its proof constructs a group from which exactly one name
must be taken. If unused offers can disappear without changing the
conditional law, truthfulness forces the choice within this group to be
deterministic at that report.

\protect\phantomsection\label{q:trace}

\textbf{Open Question 5.1 (Vanishing tolerance).}

Fix odd \(r\ge3\) and \(0<\delta<1\). In the individual model require
each registered name to be necessary. How fast can the total variation
tolerance \(\eta\) tend to zero while retaining the optimal leading term
\[
H\log(1/\delta)=\left(1-\frac{1}{2r}+o(1)\right)\log a?
\] For which \(\gamma>0\) can we take \(\eta=a^{-\gamma}\)?
\hyperref[thm:erasure]{Theorem D.1} rules out every
\(\gamma>1/v=1/(4r)\). \hyperref[sec:oneoffer]{Appendix D.1} attains the
endpoint when each department has at most one available person. Can
several offers from one department force a smaller exponent?

Even a complete answer would leave open why the coordinator should be
entitled to see the private offers. And once a reader has accepted a
shift, what else has she agreed to do?

\protect\phantomsection\label{sec:answer}

\section{6. When an answer creates another
question}\label{when-an-answer-creates-another-question}

Return to the reader who found the missing reference. The next morning
someone asks whether the older argument covers a limiting case. She can
check it quickly. A substitute would first have to reconstruct the
identification. A group that sends the question straight back to her
will record a saving in research time.

Amit Sahai (\citeproc{ref-Sahai2026}{2026}) argues that the mathematical
community bears a collective responsibility to understand advances made
with AI, while each mathematician remains free to walk away. How much
work can a group accept on those terms?

Fix what the group promises a reader of its notes. For example, someone
should check that a formal statement has the intended hypotheses,
explain where an earlier argument enters and decide whether the group
can rely on the result in a specified application. A reasoned decision
to withhold endorsement completes the review. A successful run of the
proof checker alone leaves these questions open.

Suppose a week's releases bring \(q\) claims that the group agrees to
review. Count claims at a fixed level of detail. At each generation,
conditional on a review arising, let it take \(h\) hours on average and
give rise to a mean of \(\mu<1\) further reviews the group accepts.
Assign each follow-up to one parent so that it is counted once. By
linearity of expectation, generation \(j\) contains \(q\mu^j\) reviews
on average. The expected work attributable to the week is
\(qh\sum_{j\ge0}\mu^j=qh/(1-\mu)\) hours, including work done later. For
queueing networks in which service itself generates work, see Brázdil
and Kiefer (\citeproc{ref-BrazdilKiefer2012}{2012}).

A group with 100 hours a week takes 30 claims at two hours each, with
\(\mu=1/4\). Suppose an AI tool doubles the output and halves the
reading time. If the group still takes every claim and \(\mu\) rises to
\(1/2\), the expected work rises from 80 hours to 120. Initial reading
takes 60 hours in both cases. The entire increase comes from the next
questions. These numbers are hypothetical. Even 80 hours can be too much
if fifteen of them require a specialist with ten hours to spare.

\protect\phantomsection\label{sec:second}

\subsection{6.1. How long can the second question
wait?}\label{how-long-can-the-second-question-wait}

We now replace the expected-work calculation by a scheduling problem
with a deadline on every path. Use the public cycle of
\hyperref[sec:public]{§2} with \(A_i=E_i\), \(g=3\) and \(B=4k+1\). Each
first reading generates exactly one check, which ends the exchange. The
coordinator assigns tasks to the two slots of each accepted shift. Any
worker may read any claim. Using the second slot adds no cost or load.
Readers on break do no work.

\begin{itemize}
\tightlist
\item
  For now each round brings \(w=k+1\) new claims. Each needs one slot
  that round. A reader may take two.
\item
  A first reading in round \(t\) creates one check due in a round from
  \(t+1\) through \(t+D\), where \(D\) is a positive integer. There are
  no checks pending initially.
\item
  The original reader needs one slot to perform the check. A substitute
  needs both slots of one shift to recover the context and perform the
  check. We call this a \emph{handover}.
\end{itemize}

In any schedule meeting the deadline, the first \(T\) rounds use \(wT\)
slots for first readings. If \(Q\) checks remain pending, completed
checks use \(wT-Q\) slots plus one per handover. Thus handovers plus
idle slots equal \(Q\le wD\). The cumulative number of handovers is
therefore bounded independently of \(T\) at this rate.

Use the rotation with requests from \hyperref[thm:permissions]{Theorem
3.1}. Give each worker a new claim and the check from their preceding
shift, if any. The auxiliary loads never waste recovery, so \(b\)
consecutive breaks consume \(b(k+1)\le4k+1\) units. Thus \(b\le3\), and
the check is done within four rounds.

Under this schedule the reader has been given time off. When she comes
back, her question is still waiting.

\protect\phantomsection\label{sec:return}

\subsection{6.2. May the first reader decline the next
question?}\label{may-the-first-reader-decline-the-next-question}

Suppose the reader can say, on sending the reference, that she will do
no more work on this case. Someone else must check the limiting case or
the group must change its promise.

Keep the load rule of \hyperref[sec:capacity]{§2.1} and let every reader
ask for a break. Allow any \(A_i\subseteq E_i\) and any spacing
\(g\ge3\) as in \hyperref[sec:main]{§3}. Each of the \(w=k+1\) workers
has two slots per shift. Any other worker can take over a check by using
both slots. The coordinator knows the arrival schedule, sees today's
break request, settles the roster and assigns first readings and older
checks.

After today's first readings, at most one reader may return one check
arising from a claim she read today. Returning a check permanently rules
out its first reader as the person who completes it. The first refusal
may come on any date. Subsequent refusals must be at least \(L\ge1\)
rounds apart across the group, independently of break requests.
Assignments and refusals are observable. Refusals may depend on today's
assignments. Other checks may be reassigned freely. New checks enter
their queues at the end of the round.

For a prescribed rate \(\lambda\in[0,w]\), keep the timing and slot
costs of \hyperref[sec:second]{§6.1}. The number of claims due for a
first reading in round \(t=0,1,\ldots\) is
\(a_t=\lfloor(t+1)\lambda\rfloor-\lfloor t\lambda\rfloor\).

\pandocstatementheading{\protect\phantomsection\label{thm:followup}Theorem 6.1 (A finite deadline with a right of refusal).}

Fix finite capacity \(B\) and a positive integer \(L\). A causal policy
can honor every permitted sequence of break requests and refusals and
meet a common finite deadline \(D\) measured from each first reading if
and only if \[
B\ge B^*(A,g)
\qquad\text{and}\qquad
\lambda\le w-\frac{1}{2L}.
\] \emph{Proof.} Any such policy supplies a roster policy by simulating
a path without refusals for each incoming stream of break requests. This
gives the first inequality.

For \(\lambda\ge1\) a new claim arrives every round, so a first reader
can return a check every \(L\) rounds. If refusals start at round zero
and recur at that spacing, then for \(T>D\) we need at least \[
\lfloor T\lambda\rfloor+\lfloor(T-D)\lambda\rfloor+
\left\lceil\frac{T-D}{L}\right\rceil
\] slots in the first \(T\) rounds. The three terms count first
readings, checks already due and the extra slots for returned checks
already due. There are exactly \(2wT\) slots. Dividing by \(T\) and
passing to the limit gives the second inequality. For \(\lambda<1\) it
holds automatically.

For sufficiency, start with a roster policy that meets the capacity
bound. For three readers and \(L=1\) use the rotation with requests in
\hyperref[sec:proof]{§3.2}. Let \(W_i(I)\) count the shifts of reader
\(i\) in an interval \(I\) of length \(t\). The net increase before
reflection is \(nW_i(I)-wt\), at most \(B\) since reflection only
increases the terminal load relative to the unreflected sum. Since the
shift counts sum to \(wt\), the upper bounds for the other readers give
the lower bound \[
\frac{wt-(n-1)B}{n}\le W_i(I)\le\frac{wt+B}{n}.
\] Thus each reader works on more than half the dates in every
sufficiently long interval. This surplus lets us pair refusals in
blocks. One handover uses a date with fewer arrivals. For the other, the
original reader takes two fresh claims while a colleague handles the
returned check. Alternating the choice between the two original readers
keeps each personal queue bounded. \hyperref[sec:fpairs]{Appendix B.1}
and \hyperref[sec:fblocks]{Appendix B.2} give the causal construction
and a uniform deadline. The case \(n=3\), \(L=1\) requires a different
allocation of the slots, given in \hyperref[sec:fthree]{Appendix B.3}. ∎

With five readers, unrestricted eligibility, \(g=3\), \(B=9\) and
\(L=5\), the group can accept two claims on day zero and three on each
of the next nine days, repeating forever. \hyperref[sec:ffive]{Appendix
B.4} gives a deadline of 24 rounds.

A deadline of one round fails at this rate. Choose consecutive
three-claim days and return a check on the first day. The three checks
due on the second day need at least four slots, leaving only two for the
three new claims.

\protect\phantomsection\label{q:handover}

\textbf{Open Question 6.2 (The shortest deadline).}

On a single cycle take \(A_i=E_i\) for every \(i\), \(g=3\) and
\(B=4k+1\). At \(\lambda=w-1/(2L)\), what is the least deadline \(D\)?
For five readers and \(L=5\) we have \(2\le D\le24\).

Suppose now that an explanation lets any substitute take over in one
slot. On any feasible roster this restores the rate \(w\) even with
\(D=1\). Since \(w\ge2\), we can give yesterday's returned check, if
any, to a different worker today. Distribute the remaining checks one
per remaining worker. Everyone can still read one new claim. A useful
explanation has changed who can say no.

An AI system might help the reader who found the missing reference check
the limiting case faster. It might also help her leave a record good
enough for someone else to do it. How much time would the group still
save if she never opened the file again?

\protect\phantomsection\label{sec:discussion}

\section{7. Who gets to set the
deadline?}\label{who-gets-to-set-the-deadline}

Why should the account have to circulate tomorrow?

The departmental rules in \hyperref[sec:main]{§3} obstruct a promise
while the deadline stands. A department can protect its own members by a
vote in which the reader who inherits the work has no voice. The group
might instead send the question back to the authors, defer publication
or let some work go undone. The appeal by Lozano-Robledo
(\citeproc{ref-Lozano2026}{2026}) raises precisely this possibility. A
theory of withdrawal that treats every deadline as inviolable can
quietly assign a laboratory's timetable to its critics.

In October the Advisory Group (\citeproc{ref-AGMAIOct2026}{2026a})
warned that a company selecting particular mathematicians to interpret a
release could borrow their reputations and diminish the community's say
over who takes on the work. The coordinator in our model faces the same
objection. Finding a name that meets all the constraints gives the
coordinator no authority to use it. The case for keeping an unused offer
private gives no reason to obscure a lemma's name.

The day after the exchange with Alpöge, Litt expressed some regret about
how widely his frustration had circulated while still considering it
justified (\citeproc{ref-LittFollow2026}{Litt 2026b}). Can a person keep
an objection on the record and stop being the person through whom
everyone hears it? Keeping the objection public and reconstructing the
proof are different tasks. Signing a letter can be participation in one
and withdrawal from the other.

Return to readers \(1\) and \(9\) in \hyperref[sec:two]{§3.1}. When
reader \(1\) asks, reader \(9\) can accept the allowance quite
willingly. What makes that willingness indispensable is a pair of
decisions taken in rooms to which reader \(9\) was never invited. The
model gives the three readers outside the departments no vote on the
rules that leave them alone in the pool.

Even the favorable agreement in \hyperref[sec:departments]{§4} needs
scrutiny. We give the department a value for the guarantee and a
specified outside option. We let the reader compare today's costs. We
never ask for the reader's consent to registration itself. Neither the
formation of these preferences nor the choice of the outside option
follows from a record of voluntary work. What the calculation
establishes is how the power to withdraw at one stage can remove it from
someone at another.

Go back to the evening before. From her desk the first reader can see
her colleague, coat on, one hand on the door. She rereads the sentence
she has just written and deletes two words, \emph{tomorrow morning}.

We began with a mathematician who wanted to understand a proof.

What would it take to extend the same curiosity to the person on the
other side of the argument?

In asking someone to explain what they are trying to protect, we may
have given them one more thing to do.

Perhaps we can learn enough to withdraw a demand before we have
understood the person to whom we addressed it.

I wonder whether the same love of mathematics that makes it difficult to
leave a question unanswered might sometimes make it possible to let
another person go.

\newpage

\protect\phantomsection\label{sec:obstructions}

\section{Appendix A. What a local test can
miss}\label{appendix-a.-what-a-local-test-can-miss}

\protect\phantomsection\label{sec:many}

\subsection{A.1. How many departments must be
consulted?}\label{a.1.-how-many-departments-must-be-consulted}

Use the \(a\) departments and \(r\) outside readers of
\hyperref[sec:signing]{§4.2}, with \(g=2a+1\) and \(n=rg\). Each
department may bar its members from the covered shift on request dates.
Requester \(i\) can use the remaining names in \(E_i\).

\paperleadin{{\textbf{Three names.}}} A triple of positions meets every
\(E_i\) if and only if all three cyclic gaps are odd. Indeed, the
indicator of \(E_i\) alternates around the cycle except for the edge
from \(i\) to \(i+1\), whose endpoints are both zeros. If all three
positions are zeros, the two gaps avoiding this edge are even.
Conversely, if the gaps are not all odd, exactly one is odd because they
sum to \(n\). Put \(i\) at the start of that gap. The other two
positions are at odd clockwise distances from \(i\), so all three miss
\(E_i\).

\paperleadin{{\textbf{One department holds out.}}} If department \(j\)
declines the rule, each \(g\) consecutive positions contain the three
available residues \(2j,2j+1,g-1\). Their cyclic gaps modulo \(g\) are
\(1,g-2-2j,2j+1\), all odd. For the three representatives in any such
window, one gap increases by the even number \(n-g\) when measured
around the full cycle. The triple therefore serves every requester. By
\hyperref[thm:permissions]{Theorem 3.1} every proper subcollection
preserves capacity \(4k+1\).

\paperleadin{{\textbf{All departments agree.}}} Only residue \(g-1\)
remains. Each \(E_i\) consists of \(k=((r-1)/2)g+a\) terms with step
\(-2\). Since two is invertible modulo \(g\), the remaining count is
either \((r-1)/2\) or \((r+1)/2\). Both are positive and below
\(n/g=r\). Moving one name forward within a rotation still honors a
single request at \(4k+1\). No finite capacity suffices for repeated
requests at the agreed spacing, even from one designated reader.

\protect\phantomsection\label{sec:coalition}

\paperdisplaynext

\subsection{A.2. Who can restore the
guarantee?}\label{a.2.-who-can-restore-the-guarantee}

\paperleadin{{\textbf{At some finite capacity.}}} Every person needs at
least \(r\) eligible names. A pool of \(2r\) names could cover only
\(2rk<nr\) incidences. We must therefore add at least \(r+1\) names to
the \(r\) still available.

A pool \(S\) of \(2r+1\) names works exactly when all its cyclic gaps
are odd. For sufficiency, the indicator of each \(E_i\) on these
positions changes value across every gap except the one containing the
edge from \(i\) to \(i+1\). It has at least \(r\) ones. To construct
such a pool, pick any \((r+1)/2\) of the original names and add the two
positions immediately following each.

For necessity put \(c_i=|E_i\cap S|\ge r\). The sets \(E_i\) and
\(E_{i-1}\) consist, respectively, of the positions at odd and at even
backward distances from \(i\) among \(1,\ldots,2k\). They partition the
cycle with \(i\) removed. Hence \[
c_{i-1}+c_i=2r+1-\mathbf{1}_{\{i\in S\}}.
\] Let \(i\) and \(i+d\) be successive members of \(S\) in clockwise
order. At the two selected positions the right side is \(2r\), so
\(c_i=c_{i+d-1}=r\). At each intervening position the right side is
\(2r+1\). Thus \(c_i,\ldots,c_{i+d-1}\) alternate between \(r\) and
\(r+1\). The endpoints agree, so \(d-1\) is even and the gap \(d\) is
odd.

This also counts the minimum choices. Between two successive original
names the length \(2a+1\) splits into odd gaps. Their number must be
odd, so an even number of names is inserted. Inserting \(2t\) names
gives \(2t+1\) gaps. Subtract one from each and halve to get a weak
composition of \(a-t\) into \(2t+1\) parts. Thus the count is \[
[x^{(r+1)/2}]\left(\sum_{t=0}^a\binom{a+t}{2t}x^t\right)^r.
\] Here \([x^j]\) extracts the coefficient of \(x^j\). In the
fifteen-reader case \([x^2](1+3x+x^2)^3=30\).

\paperleadin{{\textbf{At the minimum capacity.}}} Each window of \(g\)
consecutive positions needs three available names, since two break sets
cover at most \(2k<n\) readers. Partitioning the cycle into \(r\)
windows gives a lower bound of \(3r\) names in total, attained by
reinstating any one department. Thus \(2r\) exceptions are necessary and
sufficient.

At equality every window has exactly three available names, since the
average is three. Subtracting the counts in consecutive windows shows
that availability is \(g\)-periodic. Write the three residues in order
as \(u,v,g-1\), where \(u<v<g-1\). By the triple test in
\hyperref[sec:many]{Appendix A.1} their gaps must all be odd.
Equivalently \(u=2j\) and \(v=2h+1\) for \(0\le j\le h<a\). Conversely
each such pair works in every window. Thus there are exactly
\(a(a+1)/2\) minimum choices. The \(a\) diagonal choices reinstate one
whole department. Each other choice divides the burden equally between
two departments, with the earlier department supplying its even residue
class and the later its odd one.

\protect\phantomsection\label{sec:recovery-minimum}

\subsection{A.3. Why 24.5 is
necessary}\label{a.3.-why-24.5-is-necessary}

Use the units of \hyperref[sec:slack]{§3.3} at \(R=10.5\). All loads
reachable from zero are integral in these units. The policy in
\hyperref[sec:slack]{§3.3} works at scaled capacity seven, so it remains
to rule out six.

Readers \(9,1,4\) can force holders \(4,9,14\), respectively. Each
\(E_i\) contains one or two of these three holders by
\hyperref[sec:many]{Appendix A.1}. Thus these rosters cover every
possible request, and every reader works under at least one of them. A
starting load above four on a date when a request is legal therefore
allows an immediate overload. At such dates restrict attention to \[
X=\{0,1,2,3,4\}^{15}.
\] For \(S\subseteq X\), let \(P_\sigma(S)\) be the set of \(x\in X\)
from which the holder sequence \(\sigma\) ends in \(S\) without any load
exceeding six. Intermediate states may lie outside \(X\). Write
\(E=\{0,\ldots,14\}\) and \(F=\{4,9,14\}\). Define \[
Q(S)=\bigcup_{e\in E}P_{(e)}(S),\qquad
\Phi(S)=Q(S)\cap\bigcap_{f\in F}\bigcup_{u\in E^4}P_{(f,u)}(S).
\] Write \(W\) for the set of winning states at dates on which a request
is permitted. If \(S\) contains \(W\), so does \(\Phi(S)\). Indeed,
after a quiet round the coordinator must be ready for a request in the
very next round. If a request forces \(f\), the coordinator has four
further choices before another request is legal. The intervening loads
evolve deterministically, so every causal response gives one of the
words \((f,u)\). Each of the three forced choices must admit such a
response. This proves \(W\subseteq\Phi(S)\subseteq Q(S)\).

Both operators are monotone in \(S\). Starting with \(X\), iterate \(Q\)
to a fixed point \(S_0\), then put \(S_{j+1}=\Phi(S_j)\). The sets
decrease, since \(\Phi(S_0)\subseteq Q(S_0)=S_0\), and each contains
\(W\).

The accompanying program \texttt{verify-recovery.py} computes these sets
by exact integer operations. It finds \(Q^5(X)=Q^6(X)=S_0\) and \[
|S_0|=1{,}918{,}868{,}854,\qquad
(|S_{10}|,|S_{11}|,|S_{12}|)=(30{,}181{,}884,128{,}948,0).
\] In particular, the zero vector cannot be winning. This proves the
lower bound \(7\cdot3.5=24.5\).

\paperleadin{{\textbf{Reproducing the calculation.}}} A node branches on
one reader's starting load \(0,\ldots,4\). Identical subtrees share a
node. For each word and each coordinate, tabulate the terminal load for
all five inputs, rejecting a path as soon as its load exceeds six or if
its final load exceeds four. Looking up the corresponding child at each
level gives the preimage. Unions and intersections act on matching
children, and summing the sizes of the five branches counts the accepted
vectors.

All iterates are downward closed because the load update is monotone. A
word that fails from zero with target \(S_0\) therefore has empty
preimage for every later target. For each of the three forced holders
the program tests all \(15^4\) continuations from zero and retains
\(252\). It uses these three families separately in every application of
\(\Phi\).

\protect\phantomsection\label{sec:finiteproof}

\section{Appendix B. A finite deadline at every admissible
rate}\label{appendix-b.-a-finite-deadline-at-every-admissible-rate}

\emph{Construction for \hyperref[thm:followup]{Theorem 6.1}.} Fix the
roster policy and a tie order. A slot reserved for an older check may go
unused. The refusal, if any, is observed before new checks enter the
queues at the end of each round.

\protect\phantomsection\label{sec:fpairs}

\subsection{B.1. How a pair of refusals pays for two
handovers}\label{b.1.-how-a-pair-of-refusals-pays-for-two-handovers}

First suppose \(w\ge3\) or \(L\ge2\). Divide time from round zero into
blocks of length \(T=2Lm\), with \(m\) large enough that \[
\frac{wT}{n}-\frac{(n-1)B}{n}>\frac T2+n.
\] This is possible since \(w>n/2\). Every reader works more than
\(T/2+n\) times per block.

Choose \(m\) low dates per block with \(w-1\) new claims each and allow
\(w\) elsewhere. For \(w-1\le\lambda\le w-1/(2L)\) each date has \(w-1\)
or \(w\) arrivals and the floor rule gives at most
\(\lceil T\lambda\rceil\le wT-m\) per block. For smaller rates every
date has at most \(w-1\). We can therefore choose low dates in advance.
Fill any shortfall with fictitious claims that cannot be returned. Keep
each fictitious check in the simulated queue, leaving the corresponding
reading and checking slots idle in the real schedule. All real refusals
remain legal, and deleting the fictitious work preserves all real
deadlines.

On a normal shift a reader takes one new claim and uses the other slot
for the oldest check still in their own queue, if any. Make two changes
to this rule.

\begin{itemize}
\tightlist
\item
  On a low date reserve a whole shift for a handover. Leave it idle if
  there is no handover to make.
\item
  On a double date one reader takes two new claims and a second worker
  spends both slots on a check previously returned by the first. This
  change preserves the day's intake.
\end{itemize}

Process all returns from one block in the next. Within the source block
pair the returns in chronological order. For each pair choose one return
for a double date, with its original reader taking the two new claims.
Send the other return to a low date. An unpaired return also goes to a
low date. Assign these returns to low dates in chronological order. At
most \(2m\) checks are returned per block, so at most \(m\) dates of
each kind are needed. The first block starts with no returns due.

Suppose two returns from the preceding block are paired, one from \(A\)
and one from \(B\). Choose \(A\) for the double reading. With the low
and double dates distinct, the group completes both handovers and takes
\(2w-1\) new claims (\hyperref[top:handover-slots]{Figure 3}). For
\(w\ge3\) the changes can also coincide, as \hyperref[sec:fblocks]{§B.2}
explains.

\protect\phantomsection\label{top:handover-slots}

\begin{figure}
\centering
\includegraphics[width=0.99\linewidth,height=\textheight,keepaspectratio,alt={Shifts for w=3. ``New'' denotes a first reading and ``own'' the oldest check in the worker's queue, if any. Each handover takes both slots. The low and double dates admit five new claims in all.}]{figures/handover-slots.pdf}
\caption{Shifts for \(w=3\). ``New'' denotes a first reading and ``own''
the oldest check in the worker's queue, if any. Each handover takes both
slots. The low and double dates admit five new claims in
all.}\label{fig:handover-slots}
\end{figure}

When the two original readers differ, alternate between them on
successive occurrences of their unordered pair, remembering the choice
across blocks. For two returns by the same reader either choice works.
Write \(r_i(j)\) for the number of returns by \(i\) in source block
\(j\), and \(b_i(j)\) for the number of times \(i\) is chosen to take
two new claims as a result. Over any interval \(J\) of complete source
blocks, \[
\sum_{j\in J}(2b_i(j)-r_i(j))\le n-1.
\] Each other reader contributes at most one by alternation. A pair from
the same reader contributes zero and a singleton contributes at most
zero. The bound holds even when future refusals depend on all preceding
choices.

\protect\phantomsection\label{sec:fblocks}

\subsection{B.2. Finding the shifts without advance
notice}\label{b.2.-finding-the-shifts-without-advance-notice}

For \(w\ge3\), start each block with no marks. Whenever an unmarked
reader works, mark one such reader that day, give that reader a normal
shift and schedule no double. Otherwise, if any worker still owes a
double reading from the preceding block, schedule one. On a low date
exclude the reader marked that day or taking two new claims, if any,
when choosing the reserved worker. Also exclude the original reader of
any check to be handed over in that reservation. If a double is also
scheduled, a third worker, distinct from the reserved worker and the
reader taking two claims, can handle the latter's returned check. Three
workers suffice even if the two checks came from the same person.

Marking takes at most \(n\) days. A reader left unmarked would have
worked more than \(n\) days on which a mark was required. If a double
reading remained due at the end, its reader had more than \(T/2\)
working days without marking. Each of those days must have discharged a
double reading, exceeding the initial total of at most \(m\).

For \(w=2\) and \(L\ge2\), schedule doubles only outside the low dates.
Whenever a worker then has a double reading due, schedule one. Every
reader works more than \(T/2\ge2m\) times. Removing the \(m\) low dates
still leaves more than \(m\) opportunities, so the same counting
argument clears all doubles. At least one normal shift remains for each
reader, since there are at most \(m\) low dates and at most \(m\)
doubles. On a low date use a worker other than the first reader of the
returned check.

It remains to bound the time spent waiting for one's own reader. For a
personal queue with \(a\) arrivals at the end of a round and
\(s\in\{0,1\}\) earlier service opportunities in that round, the update
is \(q'=[q-s]_++a\). From zero, if the sum of \(a-s\) on every interval
is at most \(C\), then \(q\le C+1\). If service is ever unused, start
the interval at the last such round. The queue was then empty and
exactly one opportunity was lost. If service was never unused, start at
zero.

On a normal shift one arrival balances one opportunity, unless the
reader returns the new check. A handover or a reservation supplies
neither. Taking two fresh claims supplies two arrivals before returns
and no opportunity. Thus for reader \(i\) the sum of \(a-s\) on an
interval is twice the number of doubles by \(i\) minus the number of
returns by \(i\). Consider an interval meeting blocks \(u\) through
\(v\). Its doubles came from sources \(u-1\) through \(v-1\). Charge at
most \(2m\) each for sources \(u-1\) and \(u\) when present. All returns
from \(u+1\) through \(v-1\) fall inside the interval, so the
alternation bound controls the remaining contribution. The queue thus
holds at most \(4m+n\) checks. Every complete future block supplies at
least one normal shift per person. Serving oldest checks first, we can
take \[
D=(4m+n+1)T.
\] The extra block covers the unfinished part of the current block. This
deadline also covers returns, which wait at most \(2T-1\) rounds.

\protect\phantomsection\label{sec:fthree}

\subsection{B.3. Three readers with a refusal possible every
round}\label{b.3.-three-readers-with-a-refusal-possible-every-round}

Suppose \(w=2\) and \(L=1\), so \(n=3\). We may use the three-reader
rotation of \hyperref[sec:proof]{§3.2} with requests at least three
rounds apart. Each requester has only one possible allowance holder, who
must be eligible under any finite guarantee. The auxiliary loads stay in
\([0,5]\) without losing recovery. The change in auxiliary load is
exactly \(3W_i-2t\), so on every interval of \(t\) rounds, \[
(2t-5)/3\le W_i\le(2t+5)/3.
\] For \(\lambda\le1\), let one worker check yesterday's claim, if any,
choosing someone other than its first reader. The other worker can take
today's claim. Now suppose \(1<\lambda\le3/2\). Each day brings one or
two claims, with at most three in any two consecutive days.

One worker reads all new claims. The other serves the oldest pending
handover whose first reader is someone else. Each day send exactly one
new check to this common queue, using the returned check if one is
returned and choosing one voluntarily otherwise. On a two-claim day the
first reader keeps the remaining check in a personal queue.

On a one-claim day choose as first reader the worker with the oldest
pending personal check among the two workers, if there is one, and use
the spare slot for it. On a two-claim day choose a worker with no
personal check. The invariant is that after a one-claim day at most one
personal check remains in the group. Hence at least one of the two
workers has an empty personal queue on the next two-claim day. A
two-claim day can then add one at a different reader. The next day
brings one claim, and if two personal checks are pending, at least one
owner works. This proves the invariant from zero. In any 18 days a
reader works at least 11 times, at most nine on two-claim days. Two
opportunities on one-claim days suffice, since at most one older
personal check can precede a given one.

The common queue gains one check daily and serves at most one, so its
length never decreases. Suppose service is unused on day \(t\) with
\(q>0\) checks waiting. All \(q\) came from today's handover worker
\(i\). Let \(d\) be the date of the oldest. On each intervening day with
a handover worker other than \(i\), that worker must have served a check
older than the one from \(d\), which was eligible and remained pending.
At most \(q-1\) such older checks were present just after \(d\).
Counting day \(d\) once in addition to those at most \(q-1\) services,
we see that \(t-d\) is at most \(q\) plus the number of days on which
\(i\) handled handovers in \([d,t)\), counting an assigned shift even
when idle. All \(q\) checks arose on distinct days when \(i\) did the
first readings in this same interval. The two roles are disjoint, giving
\[
t-d\le W_i([d,t))\le\frac{2(t-d)+5}{3}.
\] Thus \(q\le t-d\le5\). The queue grows only on days of unused
service, from at most five to at most six. In any 21 future days at
least six have a handover worker different from a given first reader, by
the upper bound on \(W_i\). Oldest eligible service therefore gives
\(D=21\).

\protect\phantomsection\label{sec:ffive}

\subsection{B.4. Five readers and 29 claims in ten
rounds}\label{b.4.-five-readers-and-29-claims-in-ten-rounds}

Take \(A_i=E_i\), \(g=3\), \(B=9\), \(L=5\) and \(\lambda=29/10\). In
the rotation of \hyperref[sec:proof]{§3.2} the auxiliary loads give
\(W_i\ge(3t-9)/5\) on every interval of length \(t\). Four consecutive
breaks would consume twelve units without waste, exceeding capacity.

Use date zero as a block with its reserved shift idle. The subsequent
blocks \(1,\ldots,10\), \(11,\ldots,20\), and so on each end on a low
date. Handle any return from date zero on date ten. Apply
\hyperref[sec:fpairs]{Appendix B.1} with at most one pair per block.
Schedule its double on the designated reader's first shift in the next
block, within four days. Returned checks wait at most 19 rounds.

Only one of the two boundary charges in \hyperref[sec:fblocks]{Appendix
B.2} is needed. If the interval contains a double by \(i\) from source
\(u-1\), it contains that reader's first shift in block \(u\). When
\(v>u\), this includes all returns by \(i\) in \(u\), so alternation
applies from \(u\) through \(v-1\). Charge only source \(u-1\), which
also suffices if \(v=u\). Without such a double, charge only source
\(u\) as before. The personal queue bound falls from nine to
\(2+(n-1)+1=7\).

In any 24 rounds each reader works at least
\(\lceil(3\cdot24-9)/5\rceil=13\) shifts. At most three dates are low
and at most three have doubles, since four doubles span at least
\(3\cdot10+1-4+1=28\) rounds inclusive. This leaves seven normal shifts
in the next 24 rounds, proving \(D=24\) suffices.

\protect\phantomsection\label{sec:waiting}

\section{Appendix C. The cost of asking for
availability}\label{appendix-c.-the-cost-of-asking-for-availability}

Under \hyperref[sec:why]{§5.1} a list \(S\) contains only departmental
registrations. Together with the \(r\) outside readers it must meet each
requester's candidate set in every window of length \(g\). A report
\(A\) is feasible if it contains such a list. A successful list is
inclusion-minimal if removing any of its names destroys success. This
property is independent of other offers. In the individual model every
subset of a department is a possible type. Truthfulness means that for
fixed reports by the other departments, reporting all available names
weakly maximizes expected payoff over subsets of those names. We impose
no prior.

\pandocstatementheading{\protect\phantomsection\label{thm:delay}Theorem C.1 (Delay under private availability).}

Let \(v=4r\), \(\lambda_0=\log(1/\delta)>0\) and use natural logarithms.
Write \(H_{\mathrm{whole}}\) and \(H_{\mathrm{ind}}\) for the least
worst-case start dates with whole departments and individual names,
respectively. Then \[
H_{\mathrm{whole}}=
\left\lceil\frac{1}{\lambda_0}
\sum_{s=2}^{a}-\log\left(1-\frac{1}{2s}\right)\right\rceil.
\] For \(a=2\) the two dates agree for every odd \(r\ge3\). As \(a\)
grows, for fixed \(r\) and \(\delta\), \[
\begin{aligned}
\lambda_0 H_{\mathrm{whole}}&=\tfrac12\log a+O_\delta(1),\\
\lambda_0 H_{\mathrm{ind}}&=\left(1-\frac{1}{2r}\right)\log a+O_{r,\delta}(1).
\end{aligned}
\] The asymptotic bounds for individual names still hold if every chosen
list must be inclusion-minimal.

\protect\phantomsection\label{sec:mass}

\paperdisplaynext

\subsection{C.1. A discount for each
report}\label{c.1.-a-discount-for-each-report}

\emph{Proof.} For each feasible report put \(x=\mathbb E[\delta^T]\).
Give each list \(S\) weight
\(\mathbb E[\delta^T\mathbf{1}_{\{\text{list}=S\}}]/x\). If \(c_j\) is
department \(j\)'s mean cost under these weights, its payoff is
\(x(v-c_j)\). Conversely any such distribution and any
\(x\in[\delta^H,1]\) can be implemented independently by drawing a list
and running a lottery on dates \(0,H\) with mean discount \(x\). This
preserves payoffs even when list and date were correlated. It need not
preserve the joint public law considered in
\hyperref[sec:erasure]{Appendix D}.

With \(s\ge2\) whole departments available, the total cost is at least
\(2r\). Some department has \(c_j\ge2r/s\). If it reports nobody,
success is still possible and its cost is zero. Truthfulness requires
the new discount to be at most \(x(1-1/(2s))\). Delete such a department
repeatedly until just one remains. For attainment choose one of the
\(s\) available departments uniformly to register all its members and
use \[
x_s=\prod_{i=s+1}^a\left(1-\frac{1}{2i}\right).
\] A department is indifferent to hiding when \(s\ge2\). Hiding when
\(s=1\) loses the guarantee. The asymptotic formula follows by summing
\(-\log(1-1/(2s))=1/(2s)+O(1/s^2)\).

\protect\phantomsection\label{sec:twooffers}

\subsection{C.2. Two departments, arbitrary
subsets}\label{c.2.-two-departments-arbitrary-subsets}

With both departments fully available, the argument of
\hyperref[sec:mass]{Appendix C.1} applied to reports of everyone or
nobody forces \(\delta^H\le3/4\). Label the departments 1 and 2 here. To
attain the bound, write \(n_j\) for the number of names offered by
department \(j\) and \(m_j\) for the fewest it needs to register if the
other department registers all its offered names. On a feasible report
put \[
b_j=\frac{n_j-m_j}{v-m_j}\le\frac12.
\] Choose one department to register all its offered names and the other
to supply a minimum completion. Choose the first department with
probability \(b_2/(b_1+b_2)\) and the second otherwise. If both numbers
vanish either choice works. The expected cost above \(m_j\), divided by
\(v-m_j\), is the same for both departments, namely
\(z=b_1b_2/(b_1+b_2)\le1/4\), interpreted as zero when both vanish.

Use \(x=(3/4)/(1-z)\). Each payoff is exactly \((3/4)(v-m_j)\). Since
\(0\le z\le1/4\), this choice lies in \([3/4,1]\). Hiding one's own
names restricts the set of completions while the other offers stay
fixed. It can only raise \(m_j\), leave it unchanged or destroy
feasibility.

If the minimum expected discount across feasible reports is \(3/4\),
both fully available departments must be indifferent to reporting
nobody. Each can secure at least \(3v/4\) that way and their combined
payoff is at most \(2v-2r=3v/2\). The mechanism cannot certify the
motive for any particular refusal.

\protect\phantomsection\label{sec:width}

\paperdisplaynext

\subsection{\texorpdfstring{C.3. Why the number \(4r-2\)
appears}{C.3. Why the number 4r-2 appears}}\label{c.3.-why-the-number-4r-2-appears}

\paperleadin{{\textbf{A test on a single window.}}} Write each window of
length \(g\) in increasing integer order, unwrapping the cycle if
needed. Its available positions meet every \(E_i\) if and only if their
parity changes at least twice in that order. Two changes give a triple
with both successive differences odd. The remaining cyclic gap is odd
too, so \hyperref[sec:many]{Appendix A.1} applies. With at most one
change, take \(i\) to be the last member of the first run of equal
parity. Earlier members are at even backward distances and later members
at odd forward distances. All miss \(E_i\). Empty windows fail as well.

Divide the cycle into \(r\) consecutive blocks with offsets
\(0,\ldots,2a\). Each ends in a fixed outside reader. In block \(t\) let
\(\mathcal E_t,\mathcal O_t\) be the sets of department indices of the
offered even and odd offsets, respectively, omitting the fixed position.
Parity changes within a block are unaffected by measuring offsets from
its start. Since the last offset is even, two changes require an even
offset followed by an odd one, hence a pair \(e\in \mathcal E_t\),
\(o\in \mathcal O_t\) with \(e\le o\). Define \[
\begin{aligned}
P_t&=\min \mathcal E_t, & Q_t&=\max \mathcal O_t,\\
U_t&=\max\{e\in\mathcal E_t:e\le Q_t\}, &
L_t&=\min\{o\in\mathcal O_t:o\ge P_t\}.
\end{aligned}
\] Success is equivalent to the existence of the pairs and the cyclic
inequalities \[
U_t\ge P_{t+1},\qquad Q_t\ge L_{t+1}.
\] Every window consists of a suffix of block \(t\), including its fixed
position, and the complementary prefix of block \(t+1\). Offsets of the
next block reverse parity in the unwrapped window because \(g\) is odd.

If \(U_t<P_{t+1}\), start the window at offset \(2P_{t+1}\) in block
\(t\). The suffix has no even offset followed by an odd one. The prefix
contains only odd offsets, which have the same parity in the window as
the fixed position. There is at most one change of parity. If
\(Q_t<L_{t+1}\), start at \(2Q_t+2\). The suffix has only even offsets
and the prefix has no even offset followed by an odd one. Again the test
fails.

Conversely, an odd offset in the suffix and an even offset in the prefix
give two changes with the intervening fixed position. If the prefix has
no even offset, the cut is at or before \(2P_{t+1}\le2U_t\), so the
suffix contains the pair \((U_t,Q_t)\). If the suffix has no odd offset,
the cut is after \(2Q_t+1\ge2L_{t+1}+1\), so the prefix contains
\((P_{t+1},L_{t+1})\). Either pair suffices with the fixed position.

Thus we can keep the two pairs \((P_t,L_t)\) and \((U_t,Q_t)\) in each
block. In a block maximizing \(P_t\), we can use \(P_t\) for \(U_t\) as
well, since \(P_t\ge P_{t+1}\). In a block minimizing \(Q_t\), we can
use \(Q_t\) for \(L_t\), since \(Q_{t-1}\ge Q_t\). These substitutions
preserve all inequalities, even if made in the same block. Every
inclusion-minimal successful list therefore has at most \[
K=4r-2
\] names. The smallest successful lists have \(2r\) names by
\hyperref[sec:coalition]{Appendix A.2}. The distinction matters because
a small list may require names that were never offered.

\protect\phantomsection\label{sec:bands}

\subsection{C.4. Many separate choices of a single
reader}\label{c.4.-many-separate-choices-of-a-single-reader}

To attain the bound, suppose \(a\ge K\) and split the ordered
departments into \(K\) successive groups of \(b=\lfloor a/K\rfloor\)
departments each, leaving any surplus silent. Name the groups in order
\[
P_1,L_1,\ldots,P_{r-1},L_{r-1},P_0,Q_0,
U_1,\ldots,U_{r-1},Q_1,\ldots,Q_{r-1}.
\] A department in \(P_t\) or \(U_t\) offers only its even position in
block \(t\). A department in \(L_t\) or \(Q_t\) offers only its odd
position there. One representative per group suffices by
\hyperref[sec:width]{Appendix C.3}, however the representatives are
chosen. Every group is needed. Block zero needs both its groups. In each
positive block \(t\) the next block's first even lies strictly above the
entire \(P_t\) group, forcing an even from \(U_t\) and an odd from
\(Q_t\) after it. The preceding block's last odd lies strictly below the
entire \(Q_t\) group, forcing an odd from \(L_t\) and an even from
\(P_t\) before it. This proves sharpness of \(K\).

With \(s\ge2\) offers left in a group, some member has discounted mean
cost \(c_j\ge1/s\) under the weights of \hyperref[sec:mass]{Appendix
C.1}. Dropping it preserves feasibility. Its cost becomes zero, so
truthfulness multiplies the mean discount by at most \(1-1/(sv)\).
Reduce every group to one member. Since \(-\log(1-u)\ge u\), \[
\lambda_0 H_{\mathrm{ind}}\ge\frac K v\sum_{s=2}^{b}\frac1s
\ge\frac K v(\log b-1).
\]

\protect\phantomsection\label{sec:lottery}

\subsection{C.5. A lottery over registration
counts}\label{c.5.-a-lottery-over-registration-counts}

We need a lottery that works even when a department offers several
names. Group the possible lists by their distribution of costs. Use one
tree for each nonincreasing sequence \(q_1,\ldots,q_d\) of positive
counts at most \(2r\) with sum at most \(K\). There are \(M_r\) such
sequences. At step \(s\) branch over all \(a\) departments. A leaf has
value one if its path names distinct departments and some available
inclusion-minimal list charges exactly \(q_s\) names to the department
at each step \(s\) and zero elsewhere. Give all other leaves value zero.
At each enabled leaf choose any witnessing list.

For step \(s\) set \(p_s=v/q_s\). From child values \(F_e\) compute the
parent value and the probabilities of descent at a positive parent by \[
F=\left(a^{-1}\sum_e F_e^{p_s}\right)^{1/p_s},
\qquad \Pr(e)=a^{-1}(F_e/F)^{p_s}.
\] Let \(x\) be the average of the root values. Choose a tree
proportionally to its root value and descend to a leaf. Independently
use the date lottery of \hyperref[sec:mass]{Appendix C.1} with mean
discount \(x\le1\). A feasible report enables a path in at least one
tree. Keeping only that path in the successive sums gives
\(x\ge M_r^{-1}a^{-K/v}\), enough for the claimed deadline after
rounding up.

Adding offers can only enable leaves. A different witness at an already
enabled leaf has the same departmental costs, so it cannot affect
payoffs. A newly enabled leaf must charge the reporting department,
since every witness uses a newly offered name. Raise that leaf
continuously from zero to one. Suppose the reporter is charged at step
\(j\). Along this path let \(F_s\) be the value at depth \(s\), \(h_s\)
the conditional mean cost to the reporter divided by \(v\), and
\(W_s=F_s(1-h_s)\). The total payoff divided by \(v\) is the average of
the \(W_0\) over trees, with zero contribution from a disabled tree.

Along the varying path write \(W'_s=\mathrm d W_s/\mathrm d F_s\). Away
from zero, the power mean gives
\(\mathrm d F_{s-1}/\mathrm d F_s=a^{-1}(F_s/F_{s-1})^{p_s-1}\). Only
one child varies. Differentiating
\(W_{s-1}=F_{s-1}^{1-p_s}a^{-1}\sum_e F_e^{p_s-1}W_e\) and dividing by
this derivative gives \[
W'_{s-1}=W'_s+(p_s-1)(h_{s-1}-h_s).
\] At depth \(j\) every enabled continuation charges the reporter
exactly \(q_j\), so \(h_j=1/p_j\) is constant. Consequently
\(W'_j=1-1/p_j\). Summing the derivative identities from the root to
depth \(j\) cancels this term against \((p_j-1)h_j\) and gives \[
W'_0=(p_1-1)h_0+\sum_{s=1}^{j-1}(p_{s+1}-p_s)h_s\ge0.
\] Since the counts are nonincreasing, the exponents are nondecreasing
and \(p_1\ge2\). Continuity at vanishing nodes follows from
\(0\le W_s\le F_s\). Thus enabling leaves one by one cannot hurt the
reporter. Hence
\(H_{\mathrm{ind}}\le\lceil((K/v)\log a+\log M_r)/\lambda_0\rceil\).
Together with \hyperref[sec:bands]{Appendix C.4} and \(K/v=1-1/(2r)\),
this proves the result. ∎

\protect\phantomsection\label{sec:erasure}

\section{Appendix D. When an unused offer leaves a
trace}\label{appendix-d.-when-an-unused-offer-leaves-a-trace}

Require the selected list to be inclusion-minimal. Otherwise a rule
could put unnecessary names on the list to avoid having to account for
unused offers. For a feasible report \(A\) let \(\mu_A\) be the joint
public law of the registered list \(S\) and start date \(T\). The
reports themselves are confidential. For a name \(e\in A\) with
\(\Pr_A(e\notin S)>0\), require \[
\left\|\mu_A(\cdot\mid e\notin S)-\mu_{A\setminus\{e\}}\right\|_{\mathrm{TV}}\le\eta .
\] Total variation is the largest difference in probability assigned to
any event. The smaller report is feasible because some successful list
avoids \(e\). At \(\eta=0\), once we condition on the person being
absent from the list, the rest of the announcement offers no further
evidence about whether that name was offered, with all other offers held
fixed. The probability of being selected can itself convey information.
We do not protect the contents of the reports from the coordinator.

\pandocstatementheading{\protect\phantomsection\label{thm:erasure}Theorem D.1 (An unused name).}

Let \(H_\eta\) be the least maximum start date under this condition and
the individual reporting rules of \hyperref[sec:waiting]{Appendix C}.
Set \(v=4r\), \(K=4r-2\) and \(\lambda_0=\log(1/\delta)\). For fixed
\(r,\delta\), as \(a\) grows, uniformly for \(0\le\eta\le1\), \[
H_\eta=\Theta_{r,\delta}\!\left(\log a+\min\{a,\log(1/\eta)\}\right),
\] with \(\log(1/0)=+\infty\). More precisely, for each fixed
\(\gamma>0\), \[
\lambda_0 H_{a^{-\gamma}}
\ \ge\
\left(\frac{K-1}{v}+\gamma\right)\log a-O_{r,\delta,\gamma}(1).
\] \emph{Proof.} We prove the lower bounds first, then construct one
mechanism for exact agreement and another for positive tolerance.

\paperleadin{{\textbf{One name per group.}}} Use the groups of
\hyperref[sec:bands]{Appendix C.4}, allowing unequal nonempty group
sizes. Each department offers just one name. Exactly one name per group
must be chosen since any one representative of each group suffices. Fix
a group with \(m\ge2\) active departments. Put \(X=\delta^T\),
\(x=\mathbb E X\), and let \(I_i\) indicate selection of member \(i\) of
this group. Set \(p_i=\mathbb E I_i\), \(z_i=\mathbb E[X I_i]\). If
\(x_i\) is the mean discount upon deletion of that offer, truthfulness
gives \[
x_i\le x-z_i/v.
\] For \(p_i<1\) the public law gives \(x_i\ge(x-z_i)/(1-p_i)-\eta\),
since \(X\in[0,1]\). Multiply the combined inequality by \(1-p_i\) and
sum, using \(\sum_i p_i=1\) and \(\sum_i z_i=x\). A term with \(p_i=1\)
obeys the same multiplied inequality since \(z_i=x\). Thus \[
\sum_i(1-p_i)z_i\le v(m-1)\eta,\qquad
\max_i z_i\ge\sum_i p_i z_i\ge x-v(m-1)\eta.
\] At \(\eta=0\) a member is chosen with certainty, since positive
selection probability gives positive \(z_i\). Delete a maximizer of
\(z_i\) at each step and denote the successive discounts by
\(x_m,x_{m-1},\ldots,x_1\). With \(\rho=1-1/v\), \[
x_{m-1}\le\rho x_m+(m-1)\eta,\qquad
\delta^H\le x_1\le\rho^{m-1}+\eta\sum_{j\ge1}j\rho^{j-1}=\rho^{m-1}+v^2\eta.
\] Take \(m=a-K+1\) with the other groups singletons. Together with the
logarithmic lower bound of \hyperref[sec:bands]{Appendix C.4} this gives
the asserted lower order uniformly in \(\eta\). For \(\eta=a^{-\gamma}\)
instead take \(m=\lceil c\log a\rceil\) with \(c\) large enough that
\(\rho^{m-1}\le a^{-\gamma}\). Divide the remaining departments nearly
equally among the other \(K-1\) groups. After the first group shrinks to
one, \(x_1=O_r(a^{-\gamma})\). Apply \hyperref[sec:bands]{Appendix C.4}
to each remaining group. With \(s\ge2\) offers left, some department in
that group has discounted mean cost at least \(1/s\). Deleting its offer
multiplies the mean discount by at most \(1-1/(sv)\). The product of
these factors for each group is \(O_r(a^{-1/v})\), proving the sharper
lower bound.

\paperleadin{{\textbf{Exact agreement of the two laws.}}} Each
inclusion-minimal success consists in every block of two ordered pairs
as in \hyperref[sec:width]{Appendix C.3}, possibly sharing their even or
their odd member. Record a pattern by specifying for each block whether
the evens coincide and whether the odds coincide. There are at most
\(4^r\) patterns. Order them first by total number of names and then by
a fixed tie rule.

For any fixed pattern the four indices per block satisfy \[
P_t\le U_t,\quad L_t\le Q_t,\quad
P_t\le L_t,\quad U_t\le Q_t,\quad
P_{t+1}\le U_t,\quad L_{t+1}\le Q_t.
\] These coordinates denote the selected indices of the two pairs in
each block, with no reference to unselected names. The first two
comparisons are prescribed to be equalities or strict inequalities by
the pattern. Each coordinate must belong to the reported set for its
position. These conditions are closed under coordinatewise minimum,
including strict comparisons. For instance, the minimum of two left
coordinates in a strict comparison is at most the left coordinate paired
with the smaller right coordinate, hence strictly smaller than that
right coordinate. The window argument in \hyperref[sec:width]{Appendix
C.3} shows that these comparisons suffice. Choose the first feasible
pattern and its coordinatewise least realization. Since every
minimum-size success occurs among the patterns, the chosen list has
minimum size.

Let \(j\) be the pattern's rank starting at zero. Define its score to be
\((4ra+1)j\) plus the sum of its \(4r\) coordinates, counting
repetitions. The sum lies between \(0\) and \(4r(a-1)\), so passing to a
later pattern strictly raises the score. Deleting offers either
preserves the choice or raises the score by at least one. Indeed, within
a pattern the least vector can only increase coordinatewise. Deleting an
unused name preserves the entire choice. Start at the score times the
least positive integer \(b\) with \(\delta^b\le1/2\). Any change after
hiding offers discounts even a costless success to at most the value of
complying at cost \(2r\). This implements exact agreement with
\(H=O_{r,\delta}(a)\).

\paperleadin{{\textbf{Positive tolerance.}}} Let \(M\) be the total
number of inclusion-minimal successes on the full roster, at most
\(\sum_{j=1}^K\binom{2ra}{j}\). If \(s\) of them remain available,
choose one uniformly and independently give it mean discount
\(x=\eta s/M\) by a lottery on \(0,H\), where \(\delta^H\le\eta/M\). For
department \(j\), every available list contributes the fixed nonnegative
amount \(\eta(v-|S_j|)/M\) to department \(j\)'s payoff. Suppression can
only remove terms.

Conditional on avoiding an unused name, the list has exactly the law on
the smaller report. Only the date lottery can change. Its probability of
an immediate start is \((x-\delta^H)/(1-\delta^H)\le\eta\), so the two
laws differ by at most \(\eta\). The least such \(H\) is
\(\lceil\log(M/\eta)/\lambda_0\rceil\). Since \(M=O_r(a^K)\), taking the
better of this construction and exact agreement proves the asserted
order. ∎

\newpage

\protect\phantomsection\label{sec:oneoffer}

\subsection{D.1. A case where the limiting exponent is
attained}\label{d.1.-a-case-where-the-limiting-exponent-is-attained}

Suppose each department has at most one available name. Then
\(\lambda_0 H_\eta=(K/v)\log a+O_{r,\delta}(1)\) for every
\(\eta\ge a^{-1/v}\). The lower bounds in \hyperref[sec:bands]{Appendix
C.4} and this appendix already respect the restriction. Choose uniformly
among the \(s\) available inclusion-minimal lists. Take \(M=C_r a^K\)
large enough to bound the total number of lists, with \(M/(2^v a)\)
bounding those through any given name. Count subsets of size at most
\(K\), prescribing one name in the second count.

Use mean discount \(x=(s/M)^{1/v}\). If hiding the only offer leaves
\(s'>0\) lists, write \(z=s'/s\). The department is selected with
probability \(1-z\) before the omission. Its two payoffs compare as \[
x(v-1+z)\ge xv z^{1/v},
\] by the tangent inequality for the concave power at one. Hiding that
destroys feasibility gives zero. Choose \(H\) least with
\(\delta^H\le M^{-1/v}\) and use the independent two-date lottery. This
gives \(\lambda_0 H=(K/v)\log a+O_{r,\delta}(1)\).

Deleting a name changes the mean discount by at most
\(((s-s')/M)^{1/v}\le a^{-1/v}/2\). Conditional list laws agree. For
large \(a\), \(1-\delta^H\ge1/2\), so the date laws differ in total
variation by at most \(a^{-1/v}\). With several offers from one
department, hiding one can eliminate lists charging the department for
other people too. The fraction of surviving lists then no longer
suffices for the payoff comparison. This is the difficulty in
\hyperref[q:trace]{Open Question 5.1}.

\protect\phantomsection\label{sec:lean}

\section{Lean formalization}\label{lean-formalization}

The companion files give Lean 4.35.0 proofs of all five numbered
theorems (\hyperref[thm:permissions]{3.1},
\hyperref[thm:commitment]{4.1}, \hyperref[thm:followup]{6.1},
\hyperref[thm:delay]{C.1} and \hyperref[thm:erasure]{D.1}) and six
groups of supporting results. Lean verifies the state counts and the
final emptiness result in \hyperref[sec:recovery-minimum]{Appendix A.3}
independently of the Python program. For
\hyperref[thm:permissions]{Theorem 3.1}, Lean's Comparator checked the
statement against a separate Lean specification, and three kernels
accepted the proof of that theorem.

In the
\href{https://github.com/lioristhmus/protective-withdrawal}{project
repository}, \texttt{VERIFICATION.md} gives line numbers for both
editions. The index \texttt{lean/claims.yaml} cites the original
Markdown file, \texttt{protective-withdrawal-v1.0.md}. Readers can use
the index to compare each formal statement and its assumptions with the
corresponding claim in the paper. The mathematical results are unchanged
from v1.0. Questions \hyperref[q:trace]{5.1} and
\hyperref[q:handover]{6.2} remain open.

\protect\phantomsection\label{sec:disclosure}

\section{AI and tool use disclosure}\label{ai-and-tool-use-disclosure}

I supplied the reasoning. In dialogue with me, GPT 6.3 Pro (ChatGPT on
the web) gave it mathematical form and drafted the paper. I asked Gemini
4 Neon High and Claude Fable 5.2 High to challenge the arguments from
different angles. I used Codex (\texttt{gpt-6.3-astra}, \texttt{xhigh})
for editing, verification code and figures. Codex also drafted the Lean
definitions, statements and proofs and ran the checks.

% Short labels retain the full destinations supplied by citeproc.
\AddToHook{env/CSLReferences/begin}{\raggedright}
\ExplSyntaxOn
\RenewDocumentCommand{\url}{m}{
  \seq_set_split:Nnn \l_tmpa_seq {/}{#1}
  \href{#1}{
    \str_case_e:nnF {\seq_item:Nn \l_tmpa_seq {3}} {
      {doi.org}{\mbox{DOI\,\str_range:nnn{#1}{17}{-1}}}
      {arxiv.org}{\mbox{arXiv:\str_range:nnn{#1}{23}{-1}}}
      {x.com}{Post~on~X}
      {www.ihes.fr}{PDF}
      {alpo.ge}{PDF}
      {math.mit.edu}{\str_if_in:nnTF {#1}{bridges/}{Bridge~proofs}{Verification~report}}
      {proofsandprompts.com}{\str_if_in:nnTF {#1}{comment-page}{Comment}{Blog~post}}
      {terrytao.wordpress.com}{Guest~post}
      {www.quantamagazine.org}{Article}
      {www.scientificamerican.com}{Article}
      {github.com}{GitHub}
      {agmai.org}{Statement}
    }{\seq_item:Nn \l_tmpa_seq {3}}
  }
}
% Retain the original colon-form targets alongside Pandoc's ref-KEY targets.
\let\PWbibitem\bibitem
\RenewDocumentCommand{\bibitem}{om}{
  \setlength{\itemsep}{0.50\baselineskip}
  \PWbibitem[\citeproctext]{#2}\phantomsection\label{ref:\str_range:nnn{#2}{5}{-1}}
}
\ExplSyntaxOff

\newpage

\protect\phantomsection\label{sec:references}

\section{References}\label{references}

\protect\phantomsection\label{refs}
\renewenvironment{thebibliography}[1]{\begin{CSLReferences}{1}{1}}{\end{CSLReferences}}

\end{document}